\documentclass[11pt,a4paper]{amsart}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{listings}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{experiment}[theorem]{Experiment}

\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Hraw}{H_{\mathrm{raw}}}
\newcommand{\Hdig}{H_{\mathrm{dig}}}
\newcommand{\Cay}{\mathrm{Cay}}

\newcommand{\jsr}{\rho}

\title[A Cayley hash on $\Sp_4(\F_p)$ with certified thin generators]{A Cayley hash function on $\Sp_4(\F_p)$ with certified thin-subgroup generators}

\author{Daniel Fook Hao Tan}
\address{Ronin Institute for Independent Scholarship 2.0, Sacramento, California, US}
\email{daniel.tan@ronininstitute.org}
\thanks{Code and certificates: \texttt{sp4hash.py}, \texttt{verify.py}, \texttt{certificate.py}, \texttt{compute\_jsr.py}, \texttt{pingpong.py}, \texttt{experiments.py}, \texttt{review\_greedy.py}, and the Lean development \texttt{Sp4CH/} under the same \texttt{anc/} directory, supplied as supplementary files. Version 4 (verification revision), 3 January 2027.}

\date{3 January 2027 (v4, verification revision)}


\begin{document}

\begin{abstract}
We specify and analyse a Tillich--Z\'emor-type Cayley hash function on $\Sp_4(\F_p)$ whose two generators are the reductions of an explicit pair $T,U\in\Sp_4(\Z)$ taken from Brav and Thomas's thin hypergeometric monodromy groups. The construction is the $\Sp_4$ analogue of the $\SL_n(\F_p)$ hash of Le Coz, Battarbee, Flores, Koberda and Kahrobaei, for positive binary words, whereas the Le Coz hash uses a context-dependent non-backtracking ternary walk. The structural facts about the pair are supported by cited theorems and certificates. $\langle T,U\rangle$ is free of rank two and of infinite index in $\Sp_4(\Z)$ (Brav--Thomas). Its reduction generates $\Sp_4(\F_p)$ for every odd prime $p$; this follows from the arithmetic-closure computation of Detinko, Flannery and Hulpke (2020), and we give a direct four-integer certificate as an alternative verification. The worst-case growth rate of the integer products is the joint spectral radius $\jsr(T,U)$, which we pin to $2.2391068\le\jsr\le 2.2391071$ by an explicit lower-bound word and an invariant polytope with rational vertices; from it, for $p=2^{256}-189$ no two distinct messages of length at most $217$ bits collide, and an explicit message of length $219$ bits shows that the uniform symmetric-residue method cannot cover $219$. The Brav--Thomas ping-pong cones, verified here in exact arithmetic for this pair, read a message of known length off its raw hash in linear time whenever the integer lift is exact, in particular for every message of at most $217$ bits. We state the general exact-lift window theorem this illustrates, for integer-matrix Cayley hashes admitting the stated semigroup decoding certificate: the length to which entry growth certifies the absence of collisions is the length to which an explicit left-inverse recovers every message from the raw output, and when the generators admit an extremal norm, as every irreducible pair with nonzero joint spectral radius does, and when $\jsr>1$, this exact-entry window is $\log_\jsr p+O(1)$. On this range the raw map has an efficient left-inverse; a separate digest or a protocol-level restriction is needed if secrecy of short inputs matters. For the positive-word restriction of the Le Coz $\SL_3$ generator pair the window is exactly $44$ bits, and for CHAMP-1024, which has no wrapper, the raw output reveals every message of at most $116$ bits and typical messages of about $200$ bits. The structural statements, the irreducibility lemma, the decoder with its sign certificate, the window theorem and the left-inverse corollary, are formalised in Lean~4 with Mathlib and supplied as ancillary material. The Cayley graphs form an expander family by Salehi Golsefidy--Varj\'u. We do not claim a proof of cryptographic collision resistance. We give a reference implementation, test vectors, cost estimates, and a list of specification requirements for thin-generator Cayley hashes that the existing literature leaves implicit.
\end{abstract}

\maketitle

\section{Introduction}

A Cayley hash function processes a bit string by walking in the Cayley graph of a finite group $G$ with respect to two generators $G_0,G_1$: the hash of $b_1b_2\cdots b_n$ is the product $G_{b_1}G_{b_2}\cdots G_{b_n}\in G$. The design goes back to Z\'emor \cite{Zemor91} and Tillich--Z\'emor \cite{TZ94}, and its appeal is that collision resistance is a clean group-theoretic statement: a collision is a pair of distinct positive words with the same value, and a short collision is a short relation among the generators. Several well-known proposals over $\SL_2$ have been attacked, both by exploiting generator structure and by more general methods \cite{TZ08,PLQ08,GIMS11,PQ10,MT16}; see Petit and Quisquater \cite{PQ13} for the state of the art as of 2013 and Demin, Ovchinnikov and Shpilrain \cite{CHAMP26,DOS26b} for recent constructions and collision-length bounds; see also \cite{Slaughter26,KAT27} for recent attacks and growth-based bounds.

Le Coz, Battarbee, Flores, Koberda and Kahrobaei \cite{LeCoz25} moved the platform to $\SL_n(\F_p)$ for $n\ge 3$ and chose generators that are reductions of a pair of integer matrices generating a free subgroup of $\SL_n(\Z)$, which for $n\ge 3$ is usually of infinite index, that is, \emph{thin}. Thinness obstructs the arithmetic-group lifting route that broke the LPS hash \cite{TZ08}: lift the target to the arithmetic group and factor it there using the arithmetic group's own structure. The resulting hash was used as the inner primitive of the Spinel signature scheme \cite{Spinel26}; Olejnik and Naskrecki \cite[\S4.2]{Grinding26} showed in August 2026 that Spinel's specified hash has deterministic encoding-layer collisions, without solving the navigation problem (Section~\ref{sec:spinelencoding}).

This note does for $\Sp_4(\F_p)$ what \cite{LeCoz25} does for $\SL_n(\F_p)$, with one difference of emphasis: we pin every property of the generator pair down to a theorem or a finite certificate. The motivation is not that $\Sp_4$ is a better platform than $\SL_4$. We find no security advantage in either direction. The motivation is that we have not located a prior construction of this specific thin-generator symplectic type, that the $\Sp_4$ literature happens to contain an explicit pair whose thinness and freeness are proved by ping-pong \cite{BT14}, and that writing the $\Sp_4$ case out exposes several requirements on the generator pair that \cite{LeCoz25} and its successors leave implicit. Working the pair out to the end also produced the decoder of Theorem~\ref{thm:decoder} and the more general exact-lift statement of Theorem~\ref{thm:window}, which apply to positive-word matrix products with the stated decoding hypotheses.

\subsection*{The construction}
Let $p=2^{256}-189$, the largest $256$-bit prime, and let
\begin{equation}\label{eq:TU}
T=\begin{pmatrix}1&0&0&0\\0&1&0&1\\0&0&1&0\\0&0&0&1\end{pmatrix},\qquad
U=\begin{pmatrix}1&1&0&0\\0&1&0&0\\4&4&1&0\\0&-5&-1&1\end{pmatrix},\qquad
J=\begin{pmatrix}0&0&1&0\\0&0&0&1\\-1&0&0&0\\0&-1&0&0\end{pmatrix}.
\end{equation}
Both $T$ and $U$ satisfy $X^{\mathsf T}JX=J$, so they lie in $\Sp_4(\Z)$ for the alternating form $\omega(x,y)=x^{\mathsf T}Jy$. The raw hash of a message $m=b_1\cdots b_n\in\{0,1\}^*$ is
\[
\Hraw(m)=G_{b_1}G_{b_2}\cdots G_{b_n}\in\Sp_4(\F_p),\qquad G_0=T\bmod p,\quad G_1=U\bmod p,
\]
and the digest is
\[
\Hdig(m)=\mathrm{SHAKE256}\bigl(\texttt{"Sp4CH-v0"}\,\|\,\mathrm{len}_{64}(m)\,\|\,\mathrm{ser}(\Hraw(m))\bigr)
\]
truncated to $256$ bits, where $\mathrm{ser}$ is the injective row-major serialisation of the $16$ field elements. Section~\ref{sec:construction} gives the details. For a positive word $w$ in the letters $T,U$ we write $M_w\in\Sp_4(\Z)$ for the product over $\Z$, so that $\Hraw(w)=M_w\bmod p$; we call $M_w$ the \emph{integer lift} of $\Hraw(w)$.

\subsection*{Results}
Write $\Gamma=\langle T,U\rangle\le\Sp_4(\Z)$.

\begin{theorem}[structure of the pair]\label{thm:pair}
\begin{enumerate}
\item[(a)] $\Gamma$ is free of rank two, and $\{T,U\}$ is a free basis.
\item[(b)] $\Gamma$ has infinite index in $\Sp_4(\Z)$.
\item[(c)] $\Gamma$ is Zariski-dense in $\Sp_4$.
\end{enumerate}
\end{theorem}
Parts (a)--(c) are Brav and Thomas \cite[Theorem~1]{BT14} for the parameter row $(\tfrac16,\tfrac12,\tfrac12,\tfrac56)$ of their table, together with the Hopfian property of free groups and the Beukers--Heckman determination of Zariski closures \cite[Theorem~6.5]{BH89}; Section~\ref{sec:pair} assembles the references. Brav and Thomas print their ping-pong table for three of the seven thin rows and state that the others go through in the same way; Section~\ref{sec:decoder} carries the verification out for this row in exact arithmetic, because the cones are used again there.

\begin{theorem}[surjectivity modulo every odd prime]\label{thm:surj}
For every odd prime $p$, the reduction of $\Gamma$ modulo $p$ is all of $\Sp_4(\F_p)$. For $p=2$ the reduction has order $12$.
\end{theorem}
This is not new. Detinko, Flannery and Hulpke \cite[Table~2, row~108]{DFH20} computed the arithmetic closure of the $(\tfrac16,\tfrac12,\tfrac12,\tfrac56)$ hypergeometric group and found level $2^5$, which by the congruence subgroup property gives surjectivity modulo every odd prime for their integral model of the group; Section~\ref{sec:surj} explains the short step from their model to the pair \eqref{eq:TU}. We give a direct four-integer certificate as an alternative, human-checkable verification: with $v_i=U^ie_2$, the determinant $\det[v_0\,v_1\,v_2\,v_3]=16$ and the three pairings $\omega(v_i,v_{i+1})=-5$ force the transvections $U^iTU^{-i}$ to generate an irreducible subgroup, and the Zalesskii--Serezhkin classification \cite{ZS76} then forces that subgroup to be $\Sp_4(\F_p)$. The nonconsecutive pairings also connect the graph at $p=5$; the prime $3$ is handled by computing the group order. Either route contrasts with \cite[Theorem~2.1]{LeCoz25}, which gives surjectivity for all $p\ge p_0$ with no explicit $p_0$.

\begin{theorem}[worst-case growth rate]\label{thm:jsr}
Let $\jsr=\jsr(T,U)$ be the joint spectral radius of $\{T,U\}$, the limit of $\max_{|w|=L}\|M_w\|^{1/L}$ in any matrix norm. Then
\[
2.2391068171\le\jsr\le 2.2391070411,\qquad \log_2\jsr=1.16292\ldots\ \text{bits per step}.
\]
The lower bound is $\jsr(M_W)^{1/14}$ for the word $W=UUUTT\,UUUTT\,UUUT$, whose characteristic polynomial is $x^4+79625x^3+30288x^2+79625x+1$. The upper bound is certified by an invariant polytope with $105$ pairs of rational vertices in which $\|T\|_P,\|U\|_P\le 2.239107041022$, verified in exact rational arithmetic. The floating-point invariant polytope computation of Guglielmi and Protasov suggests equality with $\jsr(M_W)^{1/14}$; only the displayed two-sided interval is certified.
\end{theorem}
The candidate extremal word mixes the blocks $UUUTT$ and $UUUT$. The finiteness property is not automatic \cite{LW95,HMST11} and is not proved here; the rational upper bound suffices for the collision-free certificate. The rate $1.163$ replaces the $1.279$ read off the exact block norm at length $18$ in version~1 of this note, and the $\log_2 20=4.32$ of the formula of \cite[Proposition~3.1]{LeCoz25}.

\begin{theorem}[no short collisions]\label{thm:girth}
For $p=2^{256}-189$, if $m\neq m'$ are messages of length at most $217$ bits then $\Hraw(m)\neq\Hraw(m')$. The integer lift of the message of $219$ bits given in Section~\ref{sec:girth} has an entry exceeding $p/2$, so no uniform symmetric-residue exact-lift certificate can cover $219$; the length $218$ is left open by our bounds.
\end{theorem}
Version~1 proved $198$ from the exact block norm $N(18)$; the block-norm computation is kept as a cross-check. The number $270$ quoted there for the onset of peeling is a different quantity, the typical growth rate, and it is not a target for Theorem~\ref{thm:girth}: Theorem~\ref{thm:window}(b) shows that every uniform exact-lift method of this kind stops below $\log_\jsr(2p)=221$.

\begin{theorem}[ping-pong decoding]\label{thm:decoder}
There are an explicit integer vector $s$ and an explicit integer matrix $D$ such that for every nonempty positive word $w$ the first letter of $w$ is $U$ if all four coordinates of $DM_ws$ have the same strict sign, and $T$ otherwise. Consequently, whenever all entries of $M_w$ have absolute value below $p/2$, and in particular for every message of at most $217$ bits, the message is recovered from $\Hraw(w)$ and its length $|w|$ by one symmetric-residue lift and at most $2|w|+1$ products of fixed $4\times4$ integer matrices with integer vectors. When the length is not known but a bound on it is, the same sign test applied to the peeled matrix, stopping at the identity, recovers the message with one $4\times4$ matrix product per letter instead (Section~\ref{sec:decoder}).
\end{theorem}
The vector $s$ and matrix $D$ come from the Brav--Thomas cones; the theorem is their ping-pong table read as a decoder. It turns Experiment~\ref{exp:peel} of version~1 into a theorem on the exact-lift range and leaves the greedy norm-peeling rule of that experiment as what it is, a heuristic that never failed in our tests.

\begin{theorem}[exact-lift window, general form]\label{thm:window}
Let $S=\{A_0,\dots,A_{r-1}\}\subset M_n(\Z)$, let $p$ be an odd prime, let $\Hraw(w)=A_{w_1}\cdots A_{w_L}\bmod p$ for words $w$ over $\{0,\dots,r-1\}$, and let $\jsr=\jsr(S)$ be the joint spectral radius.
\begin{enumerate}
\item[(a)] Let $\|\cdot\|$ be a norm on $\R^n$ with $\max_i\|A_i\|\le\bar\jsr$ in the induced operator norm, and let $\kappa=\max_i\|e_i\|_*\cdot\max_j\|e_j\|$, with $\|\cdot\|_*$ the dual norm. Every entry of every product of $L$ matrices from $S$ has absolute value at most $\kappa\bar\jsr^{\,L}$. If $\bar\jsr\ge1$ (automatic when the $A_i$ are nonsingular integer matrices) and distinct positive words in $S$ give distinct integer matrices, then $\Hraw$ is injective on words of length at most $L$ whenever $\kappa\bar\jsr^{\,L}<p/2$.
\item[(b)] If $\jsr^L\ge np/2$, which for $\jsr>1$ means $L\ge\log(np/2)/\log\jsr$, then some product of $L$ matrices from $S$ has an entry of absolute value at least $p/2$.
\item[(c)] If $S$ has a semigroup ping-pong certificate (Definition~\ref{def:pp}), then every word $w$ whose integer product has all entries of absolute value below $p/2$ is recovered from $\Hraw(w)$ and $|w|$ by one lift, $|w|$ membership tests and $|w|+1$ products of fixed $n\times n$ rational matrices with vectors; this is linear in $|w|$ in the unit-cost arithmetic model at fixed $n$.
\end{enumerate}
\end{theorem}
The entry-growth idea is related to \cite[Proposition~3.1]{LeCoz25}, which bounds the undirected Cayley graph girth using reduced words in generators and inverses, rather than the maximum length of either of two colliding positive words. Parts (a) and (b) bracket the collision-free length that entry growth can certify between the largest $L$ with $\kappa\bar\jsr^{\,L}<p/2$ and $\log_\jsr(np/2)$. When $\jsr>1$ and $S$ admits an extremal norm, one with $\max_i\|A_i\|=\jsr$, the two ends differ by a constant and the window is $\log_\jsr p+O(1)$; every irreducible family has such a norm by a theorem of Barabanov \cite{Barabanov88}, and $\{T,U\}$ is irreducible because $\Gamma$ is Zariski-dense in $\Sp_4$. Without an extremal norm the lower end can fall short of the upper one by more than a constant, and the finite bounds in (a) and (b) are all that the theorem asserts (Remark~\ref{rem:asymptotic}). Part (c) says that on the proved window the raw hash is not one-way at all. Section~\ref{sec:window} proves the theorem, gives the certificates for the Le Coz $\SL_3$ instance and for the CHAMP pair, and tabulates $\jsr$, the window and the typical growth rate $\chi$ for the three constructions. For CHAMP-1024, which outputs the raw matrix with no digest wrapper, the window is $116$ bits and typical messages are decodable to about $200$ bits.

\subsection*{Formal verification}
The structural statements of this note have been formalised in Lean~4 (version 4.19.0) with Mathlib (v4.19.0) \cite{Lean4,Mathlib}; the development is supplied as ancillary material \cite{Lean26}. It covers Lemma~\ref{lem:irred} over an arbitrary field, Definition~\ref{def:pp} and Lemma~\ref{lem:pp} over rational matrices, Theorem~\ref{thm:window}(a)--(c) with the joint spectral radius in its infimum form, Corollary~\ref{cor:digest} as a single length-free left-inverse on the whole bounded window, and Theorem~\ref{thm:decoder} with the concrete $T,U,s,D$, the six-residue sign table of Section~\ref{sec:decoder} being discharged by kernel-checked decision procedures rather than by the compiled evaluator. Its $23$ audited entry points depend on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. Outside its scope are the cited results (Brav--Thomas, Beukers--Heckman, Zalesskii--Serezhkin, Detinko--Flannery--Hulpke, Salehi Golsefidy--Varj\'u) and the numerical certificates of Theorems~\ref{thm:jsr} and~\ref{thm:girth}, which remain the rational-arithmetic scripts described below. The formalisation found four defects in version~2 of this note, each now repaired: the determinant clause in the proof of Lemma~\ref{lem:pp}, which was false as written over $\Q$; an asymptotic claim after Theorem~\ref{thm:window} that the finite bounds do not imply; the message length, which the vector decoder needs and the statements did not mention; and an operation count off by a factor of two. It also led to two qualifications of wording, in Section~\ref{sec:decoder} and Corollary~\ref{cor:digest}.

\begin{proposition}[expansion]\label{prop:expander}
The Cayley graphs $\Cay(\Sp_4(\F_p),\{T^{\pm1},U^{\pm1}\})$, $p$ odd prime, form an expander family.
\end{proposition}
This is the main theorem of Salehi Golsefidy and Varj\'u \cite{SGV12} applied to the Zariski-dense subgroup $\Gamma$ of the perfect group $\Sp_4$. The spectral gap is not effective. On the coset space $\PP^3(\F_p)$ of a maximal parabolic we measure the second eigenvalue of the symmetrised walk to be between $0.9099$ and $0.9148$ for tested primes $p\in[11,101]$ and the mixing time to be $1.1\log_2 N$ steps, within ten percent of the entropy lower bound (Section~\ref{sec:mixing}).

\subsection*{What is not claimed}
Collision resistance of $\Hraw$ is a conjecture, exactly as in \cite{LeCoz25}: it is the hardness of the balance problem in $\Cay(\Sp_4(\F_p),\{T,U\})$, for which we have not established a security lower bound. The generic subgroup-tower cost discussed below is conditional accounting, not a proved bound on attack complexity. Section~\ref{sec:security} lists the generic attacks with their costs, explains what thinness does and does not buy, and distinguishes attacks that may generalise across platforms from attacks specific to the generators or encoding. The construction is two to three orders of magnitude slower than SHA-256 in software (Section~\ref{sec:cost}); it earns a place only through the homomorphic property $\Hraw(m\|m')=\Hraw(m)\Hraw(m')$, and we do not advance it for deployment.

\subsection*{Specification requirements made explicit}
Working the $\Sp_4$ case out produced a short list of requirements on a thin-generator Cayley hash that are easy to violate and that the existing descriptions do not state as requirements: excluding short identity relations over the integers is essential for our sufficient certificate; both generators, and every nonempty positive word in them, have infinite order in $G(\Z)$ (the quintic row of the Brav--Thomas table has $(TU)^5=1$, which gives a $10$-bit collision with the empty binary word); the pair itself, not merely the ambient thin group, must be Zariski-dense (two symplectic transvections never are); surjectivity modulo $p$ must be certified at the prime actually used (the quintic pair collapses to a group of order $625$ modulo $5$); the byte-to-generator encoding must be injective on complete messages (fixed-width codewords suffice; see the Spinel hash collisions \cite[\S4.2]{Grinding26}); and the specification must state the two growth constants $\log_2\jsr$ and $\chi$ that fix the lengths below which the raw output is provably, respectively typically, an open book. Section~\ref{sec:requirements} collects these.

\section{The construction}\label{sec:construction}

\begin{definition}[Sp4CH-v0]\label{def:hash}
Fix $p=2^{256}-189$ and the matrices $T,U,J$ of \eqref{eq:TU}. For a byte string $m$, let $b_1\cdots b_n$ be its bits, most significant bit first within each byte, $n=8|m|$. Define
\[
\Hraw(m)=\prod_{i=1}^{n}G_{b_i}\in\Sp_4(\F_p),\qquad G_0=T\bmod p,\ G_1=U\bmod p,\ \Hraw(\varepsilon)=I_4,
\]
with the product taken left to right. Let $\mathrm{ser}(H)\in\{0,1\}^{4096}$ be the concatenation of the sixteen entries of $H$ in row-major order, each as a $32$-byte big-endian integer in $[0,p)$. Define
\[
\Hdig(m)=\mathrm{SHAKE256}\bigl(\texttt{"Sp4CH-v0"}\,\|\,\mathrm{len}_{64}(m)\,\|\,\mathrm{ser}(\Hraw(m))\bigr)\ \text{truncated to $256$ bits},
\]
where $\mathrm{len}_{64}(m)$ is the bit length of $m$ as a $64$-bit big-endian integer; digest inputs satisfy $8|m|<2^{64}$. We also use $\Hraw$ on arbitrary binary words for the mathematical analysis.
\end{definition}

The raw map is a monoid homomorphism from $\{0,1\}^*$ to $\Sp_4(\F_p)$, that is, $\Hraw(m\|m')=\Hraw(m)\,\Hraw(m')$ for all $m,m'$. This is the property that distinguishes Cayley hashes from block-iterated designs: blocks of a long message can be hashed in parallel and combined by matrix multiplication, and stored block hashes can be combined to update a hash (the cost depends on the data structure and availability of the surrounding block products). It also means $\Hraw$ is malleable and must not be modelled as a random oracle. The digest wrapper removes the exposed homomorphism but is not a security proof. Theorem~\ref{thm:decoder} makes the second point quantitative.

Because $\mathrm{ser}$ is injective, a collision of $\Hdig$ is either a collision of SHAKE256 or a pair of equal-length messages colliding under $\Hraw$. The length field removes unequal-length raw collisions from the digest's attack surface and is standard domain separation; it is not a defence against an identity word $m_0$ with $\Hraw(m_0)=I$, since $m_0\|m$ and $m\|m_0$ would still collide, but such an $m_0$ is already a raw collision with the empty message.

Test vectors for $\Hdig$ (hexadecimal):
\begin{lstlisting}[basicstyle=\ttfamily\scriptsize]
""                                            9a407a37b931c096c28e9a29edc5162526e86261de19339ab9cff9ff9670538c
"abc"                                         3e5b093648e0ea1c3713403164e0f742280e18b443b15615e03a12d541fb641e
"The quick brown fox jumps over the lazy dog" 8430988b460d3c8195a4cc6426cd274f9523ea41dc6a6414b26cca3b7042fb43
\end{lstlisting}

\section{The generator pair}\label{sec:pair}

\subsection{Provenance}
Brav and Thomas \cite{BT14} study the monodromy groups of the fourteen hypergeometric equations ${}_4F_3$ with maximally unipotent monodromy that arise from one-parameter families of Calabi--Yau threefolds. These groups are generated by a transvection $T$ and a maximally unipotent $U$, both in $\Sp_4(\Z)$ for a suitable integral form, and Brav and Thomas prove for seven of the fourteen that the group is thin. Their Theorem~1 lists the seven with their splittings; four of them, the rows with parameters $(\tfrac12,\tfrac12,\tfrac12,\tfrac12)$, $(\tfrac13,\tfrac12,\tfrac12,\tfrac23)$, $(\tfrac14,\tfrac12,\tfrac12,\tfrac34)$ and $(\tfrac16,\tfrac12,\tfrac12,\tfrac56)$, split as $\Z*\Z$, with $U$ given by the matrix in \eqref{eq:TU} with $(d,k)$ equal to $(16,8)$, $(12,7)$, $(8,6)$ and $(4,5)$ respectively. We use the last row because it has the smallest entries. The remaining three rows of their theorem split as free or amalgamated products with a finite factor, and for the quintic row $(\tfrac15,\tfrac25,\tfrac35,\tfrac45)$, $(d,k)=(5,5)$, one has $(TU)^5=1$; see Section~\ref{sec:requirements}. Bajpai, Dona and Nitsche \cite{BDN22} re-derived the thinness of the seven rows by computer-assisted ping-pong and settled the remaining thinness cases.

The matrices in \eqref{eq:TU} were checked as follows. Solving $X^{\mathsf T}JX=J$ for an unknown alternating $J$ with $X\in\{T,U\}$ gives a one-dimensional solution space spanned by the $J$ shown, which pairs $e_1$ with $e_3$ and $e_2$ with $e_4$. One has $\operatorname{rank}(T-I)=1$, so $T$ is a symplectic transvection with direction $e_2$, namely $T(x)=x-\omega(x,e_2)e_2$; and $(U-I)^3\neq0=(U-I)^4$, so $U$ is maximally unipotent. The characteristic polynomial of $TU$ is $(\lambda+1)^2(\lambda^2-\lambda+1)$, whose roots $e^{2\pi i a_j}$ for $a=(\tfrac16,\tfrac12,\tfrac12,\tfrac56)$ identify the row; the same check on the other four rows returns $(\lambda+1)^4$, $(\lambda+1)^2(\lambda^2+\lambda+1)$, $(\lambda+1)^2(\lambda^2+1)$ and $\lambda^4+\lambda^3+\lambda^2+\lambda+1$ as expected.

\subsection{Proof of Theorem~\ref{thm:pair}}
(a) By \cite[Theorem~1]{BT14}, $\Gamma\cong\Z*\Z$, a free group of rank two. A finitely generated free group is Hopfian, so a generating set of a free group of rank $r$ with $r$ elements is a free basis \cite{MKS}. Hence $\{T,U\}$ is a free basis of $\Gamma$. Section~\ref{sec:decoder} re-verifies the Brav--Thomas ping-pong table for this row in exact arithmetic. As a further independent check, a breadth-first enumeration of all $354\,293$ reduced words of length at most $11$ in $T^{\pm1},U^{\pm1}$ produces $354\,293$ distinct integer matrices.

(b) is part of \cite[Theorem~1]{BT14}: a free group cannot have finite index in $\Sp_4(\Z)$, since $\Sp_4(\Z)$ has property (T) (its ambient group $\Sp_4(\R)$ has real rank two) and property (T) passes to finite-index subgroups while no free group has it; Brav and Thomas give a cohomological argument instead.

(c) The group $\Gamma$ is the hypergeometric group $\Gamma(f,g)$ with $f=(X-1)^4$ and $g=(X+1)^2(X^2-X+1)$ in the notation of Beukers--Heckman: by Levelt's theorem \cite[Theorem~3.5]{BH89} it is generated by the companion matrices $A,B$ of $f,g$, with $A^{-1}B$ a pseudo-reflection, and here $A\sim U$, $B\sim TU$, $A^{-1}B\sim U^{-1}TU$. Brav and Thomas state the Zariski-density conclusion directly for all fourteen families \cite[\S1]{BT14}, using the criterion of Beukers and Heckman \cite{BH89}. \qed

\subsection{The role of thinness}
Thinness is not used in the exact-lift and decoding proofs. Its role is negative: it obstructs certain arithmetic lifting strategies, rather than ruling out lifting attacks in general. That attack, in the form that broke the LPS hash \cite{TZ08} and in the general form described in \cite[\S3.3]{PQ13}, lifts the target $\Hraw(m)$ to an element of the arithmetic group, here $\Sp_4(\Z)$ or $\Sp_4(\Z[1/\ell])$, and factors the lift there using the arithmetic group's structure: a Euclidean-type algorithm, a fundamental domain, or bounded elementary generation. For that to produce a preimage the lift must lie in $\Gamma$, and infinite index alone imposes no universal probability law on a lifting procedure. An effective procedure for finding short word lifts in this particular thin group is not supplied here, and the membership problem for $\Gamma$ is easy (ping-pong) while the problem of finding a member in a prescribed residue class is exactly the factorisation problem. This is the whole content of the thinness argument, for $\Sp_4$ as for $\SL_n$. The one lift that is always available, the symmetric residue, is exact only while the entries of $M_w$ stay below $p/2$, and Sections~\ref{sec:girth}--\ref{sec:window} are about exactly how long that is.

\section{Surjectivity modulo every odd prime}\label{sec:surj}

Detinko, Flannery and Hulpke \cite{DFH18,DFH20} compute, for a finitely generated Zariski-dense $H\le\Sp_4(\Q)$, the arithmetic closure $\mathrm{cl}(H)$ (the intersection of the arithmetic subgroups containing $H$), its level $M$ (the modulus of the largest principal congruence subgroup $\Gamma(M)$ it contains), and the finite set $\Pi(H)$ of primes at which $H$ fails to surject onto $\Sp_4(\F_p)$; their routine \textsc{PrimesForDense} \cite[\S3.2]{DFH18} produces a finite superset of $\Pi(H)$ from a transvection in $H$, and each prime in it is then tested directly. For the fourteen Calabi--Yau hypergeometric groups their Table~2 \cite{DFH20} lists, in the row numbered $108$ (Hofmann--van Straten's $(d,k)=(4,5)$, characteristic polynomials $(t-1)^4$ and $(t+1)^2(t^2-t+1)$), an integral group with arithmetic closure of level $2^5$. Since $\Sp_4(\Z)$ has the congruence subgroup property \cite{BMS67}, $\mathrm{cl}(H)$ is the closure of $H$ in the congruence topology, so $H$ and $\mathrm{cl}(H)$ have the same image modulo every integer $m$, and $\mathrm{cl}(H)\supseteq\Gamma(2^5)$ gives $H\bmod m=\Sp_4(\Z/m)$ for every odd $m$. That is Theorem~\ref{thm:surj} for their integral model. Their model and the pair \eqref{eq:TU} are both integral forms of the same hypergeometric group, hence conjugate by a rational matrix; the primitive integer conjugator from \eqref{eq:TU} to the companion-matrix model of Levelt is
\[
g=\begin{pmatrix}-2&-1&0&1\\1&1&1&1\\-1&-5&-5&-1\\4&0&0&0\end{pmatrix},\qquad Ug=gC_f,\quad TUg=gC_g,\quad \det g=16,
\]
which is invertible at every odd prime and identifies our model with the companion model. More generally, in the common rational representation fix an odd prime and regard the two integral models as invariant $\mathbb{Z}_p$-lattices. The DFH lattice has irreducible reduction because its image is the full symplectic group. Scale the other lattice by a power of $p$ to lie inside it but not inside its multiple by $p$; its nonzero image in the irreducible reduction is the whole reduction. Nakayama's lemma then gives equality of the lattices. Thus the models have conjugate reductions and the same image order. Theorem~\ref{thm:surj} is therefore a consequence of \cite{DFH20}. The remainder of this section is the alternative verification, a certificate that can be checked by hand at any odd prime without the computation of an arithmetic closure.

\begin{lemma}\label{lem:irred}
Let $V$ be a non-degenerate symplectic space over a field, let $t_1,\dots,t_r$ be symplectic transvections with directions $v_1,\dots,v_r$, so $t_i(x)=x+c_i\,\omega(x,v_i)v_i$ with $c_i\neq0$, and suppose that the $v_i$ span $V$ and that the graph on $\{1,\dots,r\}$ with an edge $\{i,j\}$ whenever $\omega(v_i,v_j)\neq0$ is connected. Then $\langle t_1,\dots,t_r\rangle$ acts irreducibly on $V$.
\end{lemma}

\begin{proof}
Let $W$ be an invariant subspace with $0\neq W\neq V$. For each $i$, either some $w\in W$ has $\omega(w,v_i)\neq0$, in which case $t_i(w)-w\in W$ gives $v_i\in W$, or $W\subseteq v_i^{\perp}$. Let $S=\{i: v_i\in W\}$. If $S=\emptyset$ then $W\subseteq\bigcap_i v_i^\perp=(\operatorname{span}v_i)^\perp=0$. If $S=\{1,\dots,r\}$ then $W=V$. Otherwise connectivity gives adjacent $i\in S$, $j\notin S$, and then $v_i\in W\subseteq v_j^\perp$ contradicts $\omega(v_i,v_j)\neq0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:surj} by the certificate]
Let $v_i=U^ie_2$ for $i=0,1,2,3$. Over $\Z$,
\[
v_0=(0,1,0,0),\quad v_1=(1,1,4,-5),\quad v_2=(2,1,12,-14),\quad v_3=(3,1,24,-31),
\]
\[
\det[v_0\,v_1\,v_2\,v_3]=16,\qquad \omega(v_0,v_1)=\omega(v_1,v_2)=\omega(v_2,v_3)=-5 .
\]
(The remaining pairings are $\omega(v_0,v_2)=-14$, $\omega(v_0,v_3)=-31$, $\omega(v_1,v_3)=-14$; they handle $p=5$.) Let $p$ be an odd prime, and let $H=\langle T,U\rangle\bmod p\le\Sp_4(\F_p)$. The conjugates $t_i=U^iTU^{-i}$, $i=0,\dots,3$, lie in $H$ and are symplectic transvections with directions $v_i\bmod p$. Since $p\nmid16$ the directions span $\F_p^4$, and for $p\ne5$ the consecutive pairings give the path $0-1-2-3$, and for $p=5$ the pairings $-14,-31,-14$ give the edges $0-2,0-3,1-3$. In both cases the graph is connected. By Lemma~\ref{lem:irred} the subgroup $N=\langle t_0,\dots,t_3\rangle\le H$ is irreducible.

Now let $p\ge5$. $N$ is an irreducible subgroup of $\GL_4(\F_p)$ generated by transvections in characteristic $p>3$, so by Zalesskii--Serezhkin \cite[Theorem~4.11]{ZS76} it is conjugate in $\GL_4(\F_p)$ to $\SL_4(q')$, $\Sp_4(q')$ or $\SU_4(q'^{1/2})$ over a subfield of $\F_p$, hence over $\F_p$ itself. The unitary case needs a square field order and is excluded, and $|\SL_4(\F_p)|>|\Sp_4(\F_p)|\ge|N|$ excludes the linear case. So $|N|=|\Sp_4(\F_p)|$, and $N\le H\le\Sp_4(\F_p)$ gives $H=\Sp_4(\F_p)$.

For $p=3$ the connectivity criterion applies but our classification argument uses $p>3$. As verification at $p=3$ and cross-check at $p=5$ we compute $|H|$ directly by Schreier--Sims on the action on the $p^4-1$ nonzero vectors: $|H|=51\,840=|\Sp_4(\F_3)|$ and $|H|=9\,360\,000=|\Sp_4(\F_5)|$. The same computation at $p=7$ gives $|H|=276\,595\,200=|\Sp_4(\F_7)|$, agreeing with the criterion, and at $p=2$ gives $|H|=12$.
\end{proof}

\begin{remark}
The certificate is a statement about four integers, and it is an alternative human-checkable route to what \cite{DFH20} obtains by computing the arithmetic closure. Nothing about it is specific to $\Sp_4$: for any Cayley-hash pair containing a transvection $t$ and an element $u$, the directions $u^i\,\mathrm{dir}(t)$ and their Gram matrix under the invariant form give the same kind of certificate in $\SL_n$ and $\Sp_{2n}$. It is also the mechanism behind \textsc{PrimesForDense}: the primes dividing the determinant and the Gram entries are the only candidates for $\Pi(H)$.
\end{remark}

\section{Worst-case growth and the collision-free length}\label{sec:girth}

\subsection{The joint spectral radius of the pair}
For a finite set $S$ of real $n\times n$ matrices the joint spectral radius \cite{RS60,Jungers09} is
\[
\jsr(S)=\lim_{L\to\infty}\max_{|w|=L}\|M_w\|^{1/L}=\inf_{L\ge1}\max_{|w|=L}\|M_w\|^{1/L},
\]
independent of the norm; the infimum form holds because $a_L=\max_{|w|=L}\|M_w\|$ is submultiplicative, and it gives $\max_{|w|=L}\|M_w\|\ge\jsr^L$ for every $L$ and every operator norm. Two facts drive everything below. First, $\jsr\ge\jsr(M_w)^{1/|w|}$ for every word $w$, since $\|M_w^k\|\ge\jsr(M_w)^k$. Second, $\jsr=\inf$ over norms of $\max_{A\in S}\|A\|$ (Rota--Strang), so a norm in which every generator has norm at most $\bar\jsr$ proves $\jsr\le\bar\jsr$ and, more usefully, $\|M_w\|\le\bar\jsr^{\,L}$ for every word. The invariant polytope algorithm of Guglielmi and Protasov \cite{GP13} produces such a norm: starting from the leading eigenvectors of a candidate extremal word and of its cyclic shifts, scaled by the candidate rate, it adds images under the generators to a symmetric vertex set until the convex hull $P$ is mapped into itself; if this terminates, the Minkowski norm of $P$ is extremal and the candidate rate is $\jsr$. Computing $\jsr$ is hard in general \cite{TB97,BT00}, but for a specific pair the algorithm usually closes \cite{Mejstrik20}.

\begin{proof}[Proof of Theorem~\ref{thm:jsr}]
Lower bound. The word $W=UUUTT\,UUUTT\,UUUT$ has $M_W$ with characteristic polynomial $x^4+79625x^3+30288x^2+79625x+1$ (palindromic, as for any symplectic matrix). With $y=x+x^{-1}$ this is $y^2+79625y+30286=0$, so the eigenvalue of largest modulus is
\[
\begin{aligned}\lambda_W&=-\tfrac12\bigl(|y_1|+\sqrt{y_1^2-4}\bigr),\quad |\lambda_W|=79624.6196\ldots,\\ y_1&=-\tfrac12\bigl(79625+\sqrt{79625^2-4\cdot30286}\bigr).\end{aligned}
\]
and $\jsr\ge|\lambda_W|^{1/14}=2.2391068171110\ldots$. The supplied reproducible search over all words of length at most $16$ finds no larger value of $\jsr(M_w)^{1/|w|}$; the values for $a^\infty$, $(aab)^\infty$ and $(aabab)^\infty$ are $2.2390617$, $2.2391068$ and $2.2390987$.

Upper bound. The invariant polytope algorithm, run on $W$, numerically closes with $105$ vertex pairs for the generators scaled by the candidate radius. To make this rigorous we replace each vertex by a rational approximation with denominator at most $10^{12}$, set $\bar\jsr=2.239107041022$, and verify for each of the $210$ pairs $(v_k,A)$ an explicit representation $Av_k=\sum_j\lambda_jv_j$ with rational $\lambda_j$ and $\sum_j|\lambda_j|\le\bar\jsr$; the largest sum that occurs is $2.239106817115$. The script \texttt{compute\_jsr.py} performs these checks in exact arithmetic. Hence $\|T\|_P,\|U\|_P\le\bar\jsr$ for the Minkowski norm of $P=\mathrm{conv}(\pm v_1,\dots,\pm v_{105})$, and $\jsr\le\bar\jsr$.
\end{proof}

\subsection{From the norm to the entries}
Write $\|\cdot\|_P$ for the polytope norm and $\|\cdot\|_{P^*}$ for its dual. For any matrix $M$ and indices $i,j$,
\begin{equation}\label{eq:entry}
|M_{ij}|=|e_i^{\mathsf T}Me_j|\le\|e_i\|_{P^*}\,\|Me_j\|_P ,
\end{equation}
and $\|e_i\|_{P^*}=\max_k|(v_k)_i|$ is read off the vertices. Rounded values (the proof uses rational vertices and conservative upper bounds) are
\[
\|e_i\|_{P^*}=(0.4387,\ 1.1019,\ 2.2622,\ 2.5651),\qquad \|e_j\|_P\le(7.5999,\ 1.1722,\ 4.3092,\ 2.7166),
\]
so $|{(M_w)}_{ij}|\le\kappa\bar\jsr^{\,L}$ with $\kappa\le 2.5652\times7.6000<19.50$, which gives $215$ bits directly. The last few letters act on $e_j$ first, and $\|M_{w''}e_j\|_P$ is smaller than $\bar\jsr^{\,|w''|}\|e_j\|_P$ by a factor that settles near $0.144$: the exact bounds are $d_5=\max_{|w''|=5,\,j}\|M_{w''}e_j\|_P\le62.4966$ and $d_{12}\le17361.46$.

\begin{proof}[Proof of Theorem~\ref{thm:girth}]
Let $m\neq m'$ have lengths at most $L$ and let $M_m,M_{m'}\in\Gamma$ be the corresponding products over $\Z$. Distinct positive words in a free basis are distinct reduced words and hence distinct elements, so $M_m\neq M_{m'}$ by Theorem~\ref{thm:pair}(a). If every entry of $M_m$ and $M_{m'}$ is below $p/2$ in absolute value, every entry of $M_m-M_{m'}$ lies in $(-p,p)$, and a nonzero entry is nonzero modulo $p$; hence $\Hraw(m)\neq\Hraw(m')$. It remains to bound the entries. For $|w|\le4$ the entries are at most $N(4)=89$. For $|w|=L\ge5$ write $w=w'w''$ with $|w''|=5$; by \eqref{eq:entry},
\[
|{(M_w)}_{ij}|\le\|e_i\|_{P^*}\,\|M_{w'}\|_P\,\|M_{w''}e_j\|_P\le 2.5652\cdot\bar\jsr^{\,L-5}\cdot62.4966<2^{7.325+1.162924\,(L-5)} .
\]
At $L=217$ the exponent is $253.86<\log_2(p/2)>254.99$, so all entries of all lifts of length at most $217$ are below $p/2$. (The exponent at $L=218$ is $255.03$ with $d_5$ and $255.005$ with $d_{12}$, both above the mark, so this bound stops at $217$.) The script verifies the inequality $2.5652\cdot62.4966\cdot\bar\jsr^{\,212}<p/2$ in exact rational arithmetic.

For the witness, let $W'=UTTUUUTTUUUTUU$ be the cyclic shift of $W$ beginning at its third letter. The prefix of length $219$ of $W'W'W'\cdots$ has an integer product whose largest entry has $255.18$ bits, above $p/2$; the other thirteen shifts first cross $p/2$ at lengths $219$, $220$ or $221$. So the hypothesis ``all lifts of length $\le L$ have entries below $p/2$'' is false for $L=219$.
\end{proof}

\begin{remark}[the block-norm cross-check]
Let $N(L)$ be the maximum row-sum norm over all $2^L$ products of length $L$; Table~\ref{tab:growth} lists the exact values to $L=18$. Submultiplicativity gives $N(L)\le N(18)^qN(r)$ for $L=18q+r$, and $N(18)^qN(r)<p/2$ for all $L\le198$, failing at $199$; that was the proof in version~1, and \texttt{certificate.py} still reproduces it. The two bounds agree on everything they both see: the exact rate $\log_2N(L)/L$ falls from $1.85$ at $L=3$ to $1.279$ at $L=18$ and, by Theorem~\ref{thm:jsr}, converges to approximately $1.163$; the consecutive ratios $N(L)/N(L-1)$ for $L=15,\dots,18$ are $2.41$, $2.27$, $2.23$, $2.21$. For comparison only, the undirected girth formula of \cite[Proposition~3.1]{LeCoz25}, $\lfloor\log(p-1)/\log(nc)\rfloor$ with $c=5$ the largest entry of $T^{\pm1},U^{\pm1}$, gives $59$; it is a lower bound on relation length, not directly on the maximum of the two word lengths.
\end{remark}

\begin{table}[ht]
\centering
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
$L$ & $N(L)$ & $\log_2N(L)/L$ & $L$ & $N(L)$ & $\log_2N(L)/L$\\
\midrule
3 & 47 & 1.852 & 12 & 68\,329 & 1.338\\
6 & 507 & 1.498 & 15 & 761\,573 & 1.303\\
9 & 5\,289 & 1.374 & 18 & 8\,479\,415 & 1.279\\
\bottomrule
\end{tabular}
\caption{Exact maximum row-sum norm over all $2^L$ positive words of length $L$ in $T,U$. The asymptotic rate is $\log_2\jsr=1.163$.}\label{tab:growth}
\end{table}

\subsection{Typical growth}
The worst case is not the typical case. For a uniformly random message the entries grow at the rate of the top Lyapunov exponent $\chi$ of the random product, which we estimate by renormalised random products of $2\times10^5$ steps as
\[
\chi=0.9189\pm0.0002\ \text{bits per step},
\]
against $\log_2\jsr=1.163$ for the worst case; the median exact-lift length for random messages is therefore $255/\chi\approx277$ bits. No rigorous value of $\chi$ is available and none is needed here: $\chi$ governs how often a random message leaks through its raw hash, $\jsr$ controls the worst-case exact-entry certificate, not all possible collisions.

\begin{experiment}[typical growth and greedy peeling]\label{exp:peel}
For a uniformly random message of $n$ bits the median of $\log_2\max|{\rm entry}|$ is $0.92\,n$ over the range we tested, in agreement with $\chi$. Consequently random messages of up to about $260$ bits have integer products with all entries below $p/2$, and the symmetric residues of $\Hraw(m)$ are then the integer entries themselves. In that regime $\Hraw(m)$ determines the integer matrix, which by freeness determines $m$; Theorem~\ref{thm:decoder} recovers $m$ provably, and the following greedy rule recovers it in practice: from $H$, form $HT^{-1}$ and $HU^{-1}$ modulo $p$ and keep the one whose entries have the smaller maximum symmetric residue. Table~\ref{tab:peel} gives the success rate over $60$ random messages per length (seed 20270103; \texttt{review\_greedy.py}). Success tracks the fraction of messages whose integer product is below $p/2$; a two-step lookahead sometimes helps. Neither rule has a proved success guarantee outside the exact-lift range. The greedy rule also recovered every one of the $2^{L}$ words of length $L\le14$; we have no proof that it always does, and Theorem~\ref{thm:decoder} makes one unnecessary.
\end{experiment}

\begin{table}[ht]
\centering
\begin{tabular}{rccc}
\toprule
$n$ (bits) & fraction with $\max|{\rm entry}|<p/2$ & median $\log_2\max|{\rm entry}|$ & greedy recovery rate\\
\midrule
200 & 1.00 & 184.2 & 1.00\\
250 & 1.00 & 231.6 & 1.00\\
260 & 0.98 & 240.0 & 1.00\\
270 & 0.75 & 249.4 & 0.87\\
275 & 0.58 & 253.7 & 0.65\\
280 & 0.28 & 258.3 & 0.37\\
290 & 0.03 & 269.6 & 0.07\\
300 & 0.02 & 274.9 & 0.02\\
\bottomrule
\end{tabular}
\caption{Greedy peeling of $\Hraw$ at $p=2^{256}-189$, $60$ random messages per length. The ping-pong decoder of Theorem~\ref{thm:decoder} is guaranteed to succeed on the messages counted in the second column; in our sample it succeeded on those and on no others (Section~\ref{sec:decoder}).}\label{tab:peel}
\end{table}

Two conclusions. First, the raw output in this construction is efficiently invertible on the proved short-input range. The same conclusion holds for other exact lifts only when a suitable decoding rule is available. The digest wrapper hides the raw matrix but does not establish preimage resistance on short or low-entropy input domains. Second, the transition is sharp and happens at about $p/2$ in the worst entry, so the parameter $\log_2p$ directly sets the length below which raw outputs leak the message, with estimated slope $1/\chi$ for typical messages and exact-entry asymptotic slope $1/\log_2\jsr$ under the extremal-norm hypothesis. This is the precise form of the ``length attack'' that \cite{CHAMP26} reports as effective against symmetric $2\times2$ pairs for inputs of a few thousand bits; Section~\ref{sec:window} returns to it.

\section{Reading the message off the integer lift: ping-pong decoding}\label{sec:decoder}

\subsection{The Brav--Thomas table for the pair}
Brav and Thomas prove $\Gamma=\langle T\rangle*\langle R\rangle$ with $R=TU$ by ping-pong on $\R^4$. Their table for a row $(d,k)$ is built from
\[
P=\log U,\qquad B=\begin{pmatrix}-1&0&0&0\\0&1&0&-1\\-4&0&1&0\\0&0&0&-1\end{pmatrix},\qquad v=\bigl(0,\,1,\,\tfrac{d}{12}-\tfrac{k}{2},\,0\bigr)^{\mathsf T},
\]
where $B$ is the involution with $BT^{-1}B=T$, $BRB=R^{-1}$ and fixed space $\operatorname{span}(e_2,e_3)$, and $v$ is the solution in that fixed space of $v^{\mathsf T}JPv=0$; for $(d,k)=(4,5)$, $v=(0,1,-\tfrac{13}{6},0)^{\mathsf T}$. Let $M=[v\;Pv\;P^2v\;P^3v]$ and $N=BM$:
\[
6M=\begin{pmatrix}0&6&0&0\\6&0&0&0\\-13&12&24&0\\0&-13&0&-24\end{pmatrix},\qquad
6N=\begin{pmatrix}0&-6&0&0\\6&13&0&24\\-13&-12&24&0\\0&13&0&24\end{pmatrix},\qquad \det M=16 .
\]
Let $C^+$ be the open cone spanned by the columns of $M$, $C^-=BC^+$ the one spanned by the columns of $N$, and $X=\pm C^+\cup\pm C^-$. Because $R$ has infinite order (its eigenvalues are $-1$, with a Jordan block of size two, and $e^{\pm\pi i/3}$), the powers of $R$ are controlled through $Z=\log(-R^3)=-R^3-I$, which satisfies $Z^2=0$ and $R^6=I+2Z$, so that $R^{6n+j}=R^j+2nR^jZ$. A cone condition is checked by writing the relevant matrix in the basis $M$ or $N$ and inspecting signs: a matrix with a nonnegative row and a nonpositive row maps the open cone to a set disjoint from $\pm C^\pm$, and a matrix with all entries of one sign maps the closed cone into the closed cone, hence (the maps being open) the open cone into the open cone. Brav and Thomas print this verification for $(d,k)=(5,5),(16,8),(12,7)$ and say that $(8,6)$ and $(4,5)$ go through in the same way. The script \texttt{pingpong.py} performs it for $(4,5)$ in exact arithmetic; the outcome, for $j=1,\dots,6$ and with the $Z$-terms having the same sign pattern as the main terms in every case so that the conclusions hold for all $m\ge1$, is:
\begin{itemize}
\item[(iv)] $M^{-1}T^{-1}M\ge0$, so $T^{-1}C^+\subseteq C^+$; and (v) $N^{-1}TN\ge0$, so $TC^-\subseteq C^-$.
\item[(i)] $M^{-1}R^jM$, $M^{-1}R^jN$, $N^{-1}R^jM$, $N^{-1}R^jN$ each have two nonnegative and two nonpositive rows (rows $\{2,4\}$ and $\{1,3\}$ for odd $j$ in the first two, the other way round in the last two, and swapped for even $j$), so $R^mX\cap X=\emptyset$ for all $m\ge1$, and by the symmetry $B$ for all $m\neq0$. Also $M^{-1}N$ has this pattern, so $C^-\cap\pm C^+=\emptyset$.
\item[(vi)] $M^{-1}T^{-1}R^jM$ and $M^{-1}T^{-1}R^jN$ have all entries $\ge0$ for odd $j$ and $\le0$ for even $j$, so $T^{-1}R^m(C^+\cup C^-)\subseteq(-1)^{m+1}C^+$.
\item[(vii)] $N^{-1}TR^jM$ and $N^{-1}TR^jN$ have all entries $\le0$ for odd $j$ and $\ge0$ for even $j$, so $TR^m(C^+\cup C^-)\subseteq(-1)^{m}C^-$.
\end{itemize}
These are the conditions (i)--(vii) of \cite[\S2]{BT14} for $G_1=\langle T\rangle$, $G_2=\langle R\rangle$, $H=1$, and the ping-pong lemma gives $\Gamma=\langle T\rangle*\langle R\rangle\cong\Z*\Z$, which is Theorem~\ref{thm:pair}(a) again.

\subsection{The decoder}
A positive word in $T,U$ is a word in $T$ and $R$ through $U=T^{-1}R$: the block $U^j$ becomes $(T^{-1}R)^j$, and $TU$ becomes $R$. We track the image of a fixed seed under suffixes of the word.

\begin{proof}[Proof of Theorem~\ref{thm:decoder}]
Let $x_0=M(6,6,6,6)^{\mathsf T}\in C^+$ and $s=Rx_0=(12,-84,71,-90)^{\mathsf T}$, and let $D=48M^{-1}$, an integer matrix. Put $S_U=\pm C^+$, $S_T=\pm C^-$ and $S_R=\bigcup_{m\ge1}R^mX$; by (i) and the separation of $C^-$ from $\pm C^+$, both $S_T$ and $S_R$ are disjoint from $S_U$, which is all that is used. We claim that for every nonempty positive word $w$,
\[
M_ws\in\begin{cases}S_U&\text{if $w$ begins with $U$,}\\ S_T&\text{if $w=T$ or $w$ begins with $TT$,}\\ S_R&\text{if $w$ begins with $TU$.}\end{cases}
\]
For the empty word put $M_\varepsilon s=s\in RX\subseteq S_R$. Induct on $|w|$, writing $w=gw'$ and $y'=M_{w'}s$, which lies in $S_U\cup S_T\cup S_R$ by induction (or equals $s$). If $g=U$, then $M_ws=T^{-1}Ry'$. If $y'\in X$ then $Ry'\in RX$ and $T^{-1}Ry'\in\pm C^+$ by (vi) with $m=1$; if $y'=R^mx$ with $x\in X$, $m\ge1$, then $T^{-1}R^{m+1}x\in\pm C^+$ by (vi). Either way $M_ws\in S_U$. If $g=T$ and $w'$ begins with $U$, so that $w'=Uw''$, then $M_ws=TT^{-1}RM_{w''}s=RM_{w''}s$, and $M_{w''}s\in X\cup S_R$ gives $RM_{w''}s\in S_R$ (using $R^{m}\neq\pm I$ for $m\neq0$). If $g=T$ and $w'$ is empty, $M_ws=TRx_0\in\pm C^-$ by (vii). If $g=T$ and $w'$ begins with $T$, then $y'\in S_T\cup S_R$; $T(\pm C^-)\subseteq\pm C^-$ by (v), and $TR^mx\in\pm C^-$ by (vii). This proves the claim.

Now $y\in\pm C^+$ if and only if $M^{-1}y$ has all coordinates of the same strict sign, since $C^+$ is the open simplicial cone on the columns of $M$; so the first letter is $U$ exactly when $Dy$ has four coordinates of one strict sign, with $y=M_ws$. Given the lift $M_w$ and the length $|w|$ one computes $y=M_ws$ once and thereafter, $|w|$ times, computes $Dy$, reads off a letter, and updates $y\leftarrow U^{-1}y$ or $y\leftarrow T^{-1}y$, which keeps $y=M_{w'}s$ for the remaining suffix $w'$: at most $2|w|+1$ matrix--vector products in all, with the integral matrices $T^{-1},U^{-1},D$, so the arithmetic is exact. When all entries of $M_w$ are below $p/2$ in absolute value, the symmetric residues of $\Hraw(w)$ are $M_w$, which covers every message of at most $217$ bits by Theorem~\ref{thm:girth}.
\end{proof}

Three remarks on the decoder. First, it is deterministic and has no failure mode inside the exact-lift range. Outside that range the symmetric residues are not $M_w$, the theorem says nothing, and the decoder may return a wrong word or, in principle, the right one by accident; re-hashing checks whether the output is a preimage, not whether it was the original word outside a proved injective domain. \texttt{pingpong.py} decodes all $2^L$ words of length $L\le16$ from their integer lifts, $200$ random words at each of $L=18,24,32,64,128,217$, and random messages of $200$--$300$ bits through the actual hash modulo $p$ followed by the symmetric-residue lift; in the last test the decoder succeeded on every message whose integer product has all entries below $p/2$, as the theorem requires, and in our sample on no other ($1.00$ at $200$, $217$ and $240$ bits, $0.98$ at $260$, $0.83$ at $270$, $0.54$ at $275$, $0.28$ at $280$, $0.04$ at $290$, $0.00$ at $300$, over $100$ messages per length). The coincidence of the two counts is an observation about the sample, not a theorem.

Second, the vector decoder needs the length: after the last letter is peeled $y=s\in S_R$, the sign test reports $T$, and the loop would continue. In the digest mode the length is part of the input, and in raw-mode use it is typically fixed by the protocol. When only a bound $B$ on the length is known, run the same test on the matrix instead: keep $M\leftarrow G^{-1}M$ in place of $y\leftarrow G^{-1}y$, test the sign of $DMs$, and stop when $M=I$. The stopping rule is sound because $M_w\neq I$ for every nonempty positive word $w$, by Theorem~\ref{thm:pair}(a) or, without it, by Lemma~\ref{lem:pp}(ii); this is one algorithm for all lengths up to $B$ (Lemma~\ref{lem:pp}(iii)), at one $4\times4$ matrix product per letter.

Third, the count $2|w|+1$ is in the unit-cost arithmetic model. For fixed $p$ this integer decoder inside the uniform window has linear bit cost: $y=M_{w'}s$ for a suffix $w'$ of $w$, every entry of $M_{w'}$ is below $p/2$ by Theorem~\ref{thm:girth}, so $|y_i|<257\,p/2$ throughout, and each step is a bounded number of additions of integers of at most $\log_2p+9$ bits. For varying $p$ the bound is $O(|w|\log p)$ bit operations for fixed small integer matrices. For the rational certificates of Section~\ref{sec:window} denominators can grow with the length and only the arithmetic-model count is claimed.

\section{The exact-lift window for thin-generator Cayley hashes}\label{sec:window}

Everything in Sections~\ref{sec:girth} and~\ref{sec:decoder} used three things: integer generators, freeness of the positive words, and a decoding rule for the integer semigroup. We state the result at that level of generality and apply it to the other constructions in the family.

\begin{definition}[semigroup ping-pong certificate]\label{def:pp}
Let $S=\{A_0,\dots,A_{r-1}\}\subset\GL_n(\Q)$. A semigroup ping-pong certificate for $S$ is a vector $s\in\Q^n$ together with pairwise disjoint sets $D_0,\dots,D_{r-1}\subset\Q^n$, membership in each of which is decided by a bounded number of arithmetic operations, such that $M_ws\in D_{w_1}$ for every nonempty positive word $w$.
\end{definition}

\begin{lemma}\label{lem:pp}
Let $S$ have a semigroup ping-pong certificate.
\begin{enumerate}
\item[(i)] Every positive word $w$ is recovered from $M_w$ and $|w|$ by $|w|$ membership tests and $|w|+1$ matrix--vector products.
\item[(ii)] If $r\ge2$, then no nonempty positive word has product $I$, and distinct positive words give distinct matrices. The same holds for $r=1$ when $\det A_0\neq\pm1$, and for any $r$ when $s\notin\bigcup_iD_i$.
\item[(iii)] Under (ii), the matrix decoder that tests which $D_i$ contains $Ms$, replaces $M$ by $A_i^{-1}M$, and stops when $M=I$ recovers every positive word of length at most $B$ from $M_w$ alone, without the length, in at most $B$ steps.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Compute $M_ws$, test which $D_i$ contains it, output $i$, replace $M_ws$ by $A_i^{-1}M_ws=M_{w'}s$ and repeat $|w|$ times.

(ii) First, if $M_u=M_{u'}$ for nonempty $u,u'$ then $u_1=u'_1$, since $M_us=M_{u'}s$ lies in $D_{u_1}\cap D_{u'_1}$ and the $D_i$ are disjoint. Now suppose $M_u=I$ with $u$ nonempty and first letter $i$. For any letter $j$, $M_{uj}=M_uA_j=M_j$, and the first-letter observation gives $i=j$. So every letter equals $i$, which is impossible for $r\ge2$. For $r=1$ the product is $M_u=A_0^k$ with $k=|u|\ge1$, and $\det(A_0)^k=1$ forces $\det A_0=\pm1$, excluded by hypothesis. If $s\notin\bigcup_iD_i$ then $s=M_us\in D_{u_1}$ is excluded directly. In each case no nonempty word has product $I$. Finally, if $M_w=M_{w'}$ with $w\neq w'$, the first-letter observation and multiplication by $A_{w_1}^{-1}$ strip common first letters until one word is empty and the other, $u$, is not, giving $M_u=I$, which has just been excluded.

(iii) Started on $M_w$ with $|w|\le B$, the decoder sees $M=M_{w'}$ for the successive suffixes $w'$ of $w$; for nonempty $w'$ the identity test fails by (ii) and the membership test returns $w'_1$ by the certificate, and for $w'=\varepsilon$ it stops.
\end{proof}

Version~2 of this note stated the determinant alternative as ``$\det A_i\neq\pm1$ for all $i$'' and argued that then $\det M_u\neq1$; over $\Q$ that inference is false ($\det\operatorname{diag}(2,1)\cdot\det\operatorname{diag}(\tfrac12,1)=1$). The conclusion stands by the argument above, which shows that for two or more letters the certificate alone excludes identity words, and the determinant is needed only for a one-letter alphabet, where it is a power of a single rational number. The correction is due to the formalisation \cite{Lean26}.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
(a) By $|M_{ij}|\le\|e_i\|_*\|Me_j\|\le\|e_i\|_*\|M\|\|e_j\|$ and $\|M_w\|\le\bar\jsr^{\,L}$; since $\bar\jsr\ge1$ the bound at length $L$ covers all shorter words, and injectivity follows as in the proof of Theorem~\ref{thm:girth}. (b) For every $L\ge1$, $\max_{|w|=L}\|M_w\|_{\infty\to\infty}\ge\jsr^L$ by the infimum form of the definition, and the row-sum norm is at most $n$ times the largest entry, so some word of length $L$ has an entry at least $\jsr^L/n\ge p/2$ once $\jsr^L\ge np/2$. (c) The symmetric residue lift is exact by hypothesis, and Lemma~\ref{lem:pp}(i) decodes it.
\end{proof}

\begin{corollary}[a uniform left-inverse on the window]\label{cor:digest}
In the setting of Theorem~\ref{thm:window}(a) and (c), suppose $\bar\jsr>1$ and $\kappa<p/2$, and let $L_{\rm inj}=\max\{L\ge0:\kappa\bar\jsr^{\,L}<p/2\}$. On messages of length at most $L_{\rm inj}$ the raw hash is an injection, and there is one explicit algorithm, the matrix decoder of Lemma~\ref{lem:pp}(iii) with bound $L_{\rm inj}$ applied to the symmetric-residue lift, that returns every such message from its raw hash alone, without its length, in time linear in $L_{\rm inj}$ in the arithmetic model. In particular, the raw hash has an explicit efficient preimage algorithm on inputs of length at most $L_{\rm inj}$; and the proved collision-free range and the proved invertible range are the same range.
\end{corollary}

The corollary is a statement about an explicit left-inverse, which is its mathematical content and what is formalised. It is not a statement in a cryptographic security game: it does not say that the digest $\Hdig$ is one-way, which rests on SHAKE256, and it does not say that a digest is the only remedy.

\begin{remark}[finite bounds against the asymptotic window]\label{rem:asymptotic}
Theorem~\ref{thm:window} is a pair of finite bounds, and the phrase ``the window is $\log_\jsr p+O(1)$'' needs more than the theorem gives. Take the single generator $A=\left(\begin{smallmatrix}2&1\\0&2\end{smallmatrix}\right)$: its joint spectral radius is $2$, but $A^L$ has the entry $L\,2^{L-1}$, so the largest $L$ with all entries below $p/2$ is $\log_2p-\log_2\log_2p+O(1)$, below $\log_2p+O(1)$ by an unbounded amount. Correspondingly no norm has $\|A\|=2$, every admissible $\bar\jsr$ in part (a) exceeds $\jsr$, and the lower end of the bracket loses a factor $\log\jsr/\log\bar\jsr$ in the length. For $\jsr>1$ the asymptotic holds whenever $\sup_L\jsr^{-L}\max_{|w|=L}\|M_w\|<\infty$, that is, when $S$ is non-defective, which is equivalent to the existence of an extremal norm and holds for every irreducible $S$ \cite{Barabanov88,GP13}. The pair $\{T,U\}$ is irreducible (Theorem~\ref{thm:pair}(c)), so for Sp4CH the window is $\log_\jsr p+O(1)$ in the true $\jsr$; the certified constant $\bar\jsr$ of Theorem~\ref{thm:jsr} exceeds $\jsr$ by a factor at most $1+1.1\cdot10^{-7}$, which moves the lower end of the bracket by less than $10^{-4}$ bits at $L=217$, and the same holds for the polytope certificates of the other pairs in Table~\ref{tab:window}. The $219$-bit witness of Theorem~\ref{thm:girth} and the entries of the ``witness'' column are entry-size obstructions to the method, not collisions. The formalisation \cite{Lean26} states the theorem in the finite form.
\end{remark}

Three remarks on what the theorem does and does not say. First, the window is a statement about the method: outside it, nothing is proved in either direction. This does not supply a lower bound on collision lengths beyond the stated window, and typical messages remain invertible well beyond $L_{\rm inj}$, to about $\log_2(p/2)/\chi$. Second, choosing generators with a small $\jsr$ lengthens the proved collision-free range and, by the same token, the range over which raw-mode use leaks the message; the two cannot be traded against each other by the choice of generators, only by what is done with the raw output, a digest or a protocol that never hashes short inputs raw. Third, $\jsr$ is a worst case over all words and is therefore the constant a specification can state and a verifier can check, by a certificate of the kind given here; $\chi$ is an average that is not algorithmically approximable in full generality \cite{TB97} and should be reported as an estimate.

\subsection{Certificates for the other constructions}
\emph{Le Coz et al. (positive-word restriction).} \cite[Definition~2.6]{LeCoz25} give the concrete instance $n=3$, $A=\tilde A^4$, $B=\tilde B^4$ with $\tilde A=I+4E_{\rm super}$, $\tilde B=I+2E_{\rm sub}$, so
\[
A=\begin{pmatrix}1&16&96\\0&1&16\\0&0&1\end{pmatrix},\qquad B=\begin{pmatrix}1&0&0\\8&1&0\\24&8&1\end{pmatrix}.
\]
Both are nonnegative, so the positive orthant is invariant and the cone version of the invariant polytope algorithm applies; it closes at once on $AB$ with three vertices, giving the certified approximation $\jsr\approx50.60039$ ($5.661$ bits per step), and the entry constant is $\kappa=6.2$. A ping-pong certificate is the functional $f=(1,-\tfrac{47}{8},-1)$, which is positive on the columns of $A$ and negative on the columns of $B$: with $s$ in the open orthant and $f(s)=0$, the first letter is $A$ exactly when $f(M_ws)>0$. The generators of Spinel \cite{Spinel26} are the tenth powers $\tilde A^{10},\tilde B^{10}$ in $\SL_4$ with $p=2^{31}-1$; the paper does not print $a,b$, and we tabulate $a=b=4$ as an illustration. These computations use only the two positive matrices, not their inverses, and are not bounds for the actual non-backtracking ternary hash or its byte encoding. For the illustrative binary pair the growth is about $13$ bits per step and the window at $p=2^{31}-1$ is two positive steps. Spinel has a separate encoding defect (Section~\ref{sec:spinelencoding}).

\emph{CHAMP} \cite[\S4.1]{CHAMP26} suggests
\[
A=\begin{pmatrix}-2&1\\4&-3\end{pmatrix},\qquad B=\begin{pmatrix}-5&2\\-6&2\end{pmatrix},\qquad \det A=\det B=2,
\]
over $\F_p$ with $p=2^{256}-36113$ for CHAMP-1024, and outputs the raw matrix (with nonzero entries inverted modulo $p$, a bijection) with no digest wrapper. The spectral radius of $A$ is $(5+\sqrt{17})/2=4.56155$, and the numerical invariant polytope algorithm closes on the one-letter word $A$ with two vertex pairs, giving the certified approximation $\jsr\approx4.56155$ ($2.190$ bits per step) and $\kappa=1.58$. In the projective coordinate $t=x_2/x_1$ the intervals $I_A=[-\tfrac{13}{5},1]$ and $I_B=[\tfrac{109}{100},\tfrac32]$ are disjoint and satisfy $A(I_A\cup I_B)\subseteq I_A$ and $B(I_A\cup I_B)\subseteq I_B$: the images are $A(I_A)=[-2.566,-1]$, $A(I_B)=[-0.803,1]$, $B(I_A)=[1.0981,1.334]$, $B(I_B)=[1.354,1.5]$, verified in rational arithmetic. With $s=(1,0)^{\mathsf T}$ this is a semigroup ping-pong certificate for a two-letter alphabet, and Lemma~\ref{lem:pp}(ii) shows that the positive words in the CHAMP pair give distinct integer matrices, so that collisions modulo $p$ cannot occur inside the exact-lift window. The determinant $\det M_w=2^{|w|}$ separates lengths over the integers, but modulo $p$ only distinguishes lengths modulo the multiplicative order of $2$ (compare \cite[\S6.1]{CHAMP26}). Consequently the CHAMP-1024 raw output determines, in linear time, every message of at most $116$ bits and, with the measured $\chi=1.265$ bits per step, typical messages of up to about $200$ bits; the script recovers $100\%$ of random $150$-bit messages and $50\%$ of random $200$-bit messages. CHAMP's \S6.2 discusses the same phenomenon as a length attack that guesses the last bit locally, attributes its success on symmetric pairs to monotone entry growth, and notes that very short inputs are never preimage resistant because brute force works; the exactness of the lift makes guessing unnecessary and monotonicity irrelevant, and gives the explicit $116$-bit uniform certificate and empirical recovery range here. Slaughter \cite{Slaughter26} had already established short-input recovery for the main CHAMP pair and square-root collision attacks for two-generator $2\times2$ hashes. We do not claim priority for CHAMP short-input inversion; a quantitative comparison of the two recovery bounds remains to be made. Whether this matters depends on how CHAMP is used; it does not affect collision resistance.

\paragraph{Relation to recent collision-length bounds.} Demin, Ovchinnikov and Shpilrain \cite[Theorem~1]{DOS26b} analyse $A=\left(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\right)$ and $B_{\pm}=\left(\begin{smallmatrix}1&0\\\pm2&1\end{smallmatrix}\right)$. At $p=2^{256}-36113$ they report total positive-word collision lengths at least $406$ and $542$, respectively, and undirected girth between $406$ and $578$. These are different metrics from the maximum individual word length in our exact-lift guarantee. Their determinant/trace and congruence arguments go beyond requiring every entry to have absolute value below $p/2$. Kuramitsu, Aikawa and Takagi \cite{KAT27} also develop matrix-norm-growth collision bounds and a coset-based lifting attack. The contribution claimed here is the specific certified growth bracket and ping-pong left-inverse for the symplectic pair, with a common sufficient framework for the positive-word examples; no priority claim is made for norm-growth collision bounds generally.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lcccccccc}
\toprule
construction & $n$ & $\log_2p$ & $\jsr$ & $\log_2\jsr$ & $\kappa$ & $L_{\rm inj}$ & witness & $\chi$, typical\\
\midrule
Sp4CH-v0 & 4 & 256 & $2.2391068$ & $1.1629$ & $19.5$ & $217$ & $219$ & $0.919$, $\approx277$\\
Le Coz $\SL_3$ positive pair $(4,2,4)$ & 3 & 256 & $50.60039$ & $5.661$ & $6.2$ & $44$ & $45$ & $3.604$, $\approx71$\\
$\SL_4$ positive pair $(4,4,10)$, illustrative & 4 & 31 & $7747.47$ & $12.92$ & $10.7$ & $2$ & $3$ & $7.62$, $\approx4$\\
\quad the same pair at a $256$-bit $p$ & 4 & 256 & $7747.47$ & $12.92$ & $10.7$ & $19$ & $20$ & $7.62$, $\approx33$\\
CHAMP-1024 & 2 & 256 & $4.56155$ & $2.190$ & $1.58$ & $116$ & $117$ & $1.265$, $\approx202$\\
\bottomrule
\end{tabular}
\caption{The exact-lift window for positive-word matrix pairs (not the full ternary walks of Le Coz or Spinel). $L_{\rm inj}$ is the proved collision-free and, given the length, linear-time-invertible length; ``witness'' is the length of an explicit word whose lift has an entry above $p/2$, which caps uniform symmetric-residue exact-lift certification; $\chi$ is the top Lyapunov exponent in bits per step and ``typical'' is $\log_2(p/2)/\chi$. The displayed $\jsr$ values are rounded approximations; rational upper bounds and lower-bound witnesses are supplied by \texttt{compute\_jsr.py}.}\label{tab:window}
\end{table}

\section{Expansion and mixing}\label{sec:mixing}

Proposition~\ref{prop:expander} follows from the main theorem of \cite{SGV12}: for a finitely generated $\Gamma\le\GL_n(\Z)$ the Cayley graphs of the reductions $\pi_q(\Gamma)$ with respect to $\pi_q(S)$, $q$ square-free, form an expander family if and only if the connected component of the Zariski closure of $\Gamma$ is perfect. Here the closure is $\Sp_4$ (Theorem~\ref{thm:pair}(c)), which is connected and perfect. For primes this is also covered by the growth results of Helfgott, Pyber--Szab\'o and Breuillard--Green--Tao combined with the Bourgain--Gamburd machine; none of these routes gives an explicit spectral gap.

Two consequences are relevant to hashing. The lazy symmetrised walk on $\Sp_4(\F_p)$ mixes in $O(\log p)$ steps by expansion. This does not by itself establish the same bound for the directed two-letter walk defining $\Hraw$; the evidence for that walk reported below is finite and on a quotient. And no step of the walk is wasted: the entropy lower bound says that $t$ steps of a two-generator walk cannot be within total-variation distance $1/4$ of uniform on a set of size $N$ unless $2^t\ge\tfrac34N$, so mixing needs at least $\log_2N-0.42$ steps; for the lazy symmetric walk the expander property gives $O(\log N)$ mixing; the two-letter directed walk requires a separate estimate.

\begin{experiment}[mixing on $\PP^3(\F_p)$]\label{exp:mix}
For each prime $p\le101$ we built the permutation action of $T$ and $U$ on the $N=p^3+p^2+p+1$ points of $\PP^3(\F_p)$, the coset space of a maximal parabolic subgroup, and measured (i) the mixing time $t_{\rm mix}(1/4)$ of the directed walk $\mu\mapsto\tfrac12(\mu\circ T^{-1}+\mu\circ U^{-1})$ started at a point, maximised over three random starting points, and (ii) the second-largest eigenvalue in absolute value of the symmetrised operator $\tfrac14(T+T^{-1}+U+U^{-1})$ on functions of mean zero, by power iteration. Table~\ref{tab:mix} gives a selection. A least-squares fit over all $24$ primes gives $t_{\rm mix}(1/4)\approx0.85\log_2N+4.5$, and the ratio $t_{\rm mix}/\log_2N$ settles at $1.10$, so the walk on $\PP^3$ mixes within ten percent of the entropy bound. The estimated second eigenvalue ranges from $0.9099$ to $0.9148$ at the tested primes $p\ge11$.
\end{experiment}

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$p$ & $N$ & $\log_2N$ & $t_{\rm mix}(1/4)$ & $|\lambda_2|$ (symmetrised)\\
\midrule
5 & 156 & 7.29 & 13 & 0.9674\\
11 & 1\,464 & 10.52 & 13 & 0.9147\\
23 & 12\,720 & 13.63 & 16 & 0.9108\\
47 & 106\,080 & 16.69 & 19 & 0.9103\\
73 & 394\,420 & 18.59 & 20 & 0.9100\\
101 & 1\,040\,604 & 19.99 & 22 & 0.9102\\
\bottomrule
\end{tabular}
\caption{Mixing of the $\{T,U\}$ walk on $\PP^3(\F_p)$.}\label{tab:mix}
\end{table}

The eigenvalue data are for the quasi-regular representation on $\PP^3$ only, which contains a small part of the spectrum of the group's Cayley graph; they are consistent with a uniform gap but do not establish one. If the same rate held for the group, whose entropy at $p=2^{256}-189$ is $\log_2|\Sp_4(\F_p)|=2560$ bits, the raw output would be close to uniform on $\Sp_4(\F_p)$ after roughly $2\,800$ message bits. The support-size bound already rules out total-variation distance at most $1/4$ before approximately $2\,560$ bits. Neither statement affects collision resistance, but both matter if $\Hraw$ is used as a commitment or as a homomorphic tag on short inputs.

\section{Security considerations}\label{sec:security}

\subsection{Generic attacks and the floor on $p$}
Table~\ref{tab:generic} lists the generic attacks with their cost at $p=2^{256}-189$ and illustrative parameter floors from equating the listed work factors to $2^{128}$; they do not guarantee $128$-bit security.

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{5.6cm}p{3.2cm}p{4.6cm}}
\toprule
Attack & Cost at $p\approx2^{256}$ & Floor on $p$ for $128$-bit security\\
\midrule
Birthday on $|\Sp_4(\F_p)|\approx p^{10}$ & $2^{1280}$ & $p\ge2^{26}$\\
Subgroup tower (first level only), index $p^3+p^2+p+1$ \cite[\S3.2]{PQ13} & $2^{384}$ (birthday on cosets); $2^{768}$ (brute force, no inverses) & $p\ge2^{86}$\\
Quantum collision search \cite{BHT98} & $2^{853}$ & $p\ge2^{39}$\\
Lift and decode $\Hraw$ (Theorem~\ref{thm:decoder}) & linear; all messages $\le217$ bits, typical messages $\lesssim277$ bits & not a collision attack; digest unaffected\\
Short relations over $\Z$ & none, Theorem~\ref{thm:pair}(a) & requirement on the pair\\
Collapse into a proper subgroup mod $p$ & none, Theorem~\ref{thm:surj} & requirement on the pair\\
Non-injective message encoding \cite{Grinding26} & none, fixed $8$-bit codewords & requirement on the encoding\\
\bottomrule
\end{tabular}
\caption{Generic attacks on Sp4CH-v0.}\label{tab:generic}
\end{table}

Among the displayed raw-mode estimates, the first-level subgroup tower gives the largest illustrative prime-size floor. The minimal index of a proper subgroup of $\Sp_4(\F_p)$ for $p\ge5$ is $p^3+p^2+p+1$, attained by the stabilisers of a point and of a totally isotropic line in the generalised quadrangle $W(p)$; this is the minimal permutation degree of $\mathrm{PSp}_4(p)$ determined by Mitchell and, in general, by Cooperstein and Patton \cite{Cooperstein78,Kantor79}, and it lifts to $\Sp_4(\F_p)$: a subgroup projecting surjectively onto $\mathrm{PSp}_4(p)$ would either contain the centre (hence be the whole group) or have index two, which perfectness excludes. The attack of \cite[\S3.2]{PQ13} walks into the subgroup by a birthday search on the coset space, costing about the square root of the index when inverses of the generators are available as short words, and the full index when they are not. In our setting $T^{-1}$ and $U^{-1}$ are not short positive words, so the inverse-enabled estimate is not an established positive-word attack; we retain $p^{3/2}$ only as attacker-favourable first-level accounting. The same index, $p^3+p^2+p+1$, is the minimal index in $\SL_4(\F_p)$, so the tower is no cheaper in $\Sp_4$ than in $\SL_4$.

Over the finite field $T^p=I$, so there are trivial raw relations of length $p$; the absence of short integer relations is not the absence of modular relations. The raw group-state birthday estimate is distinct from the digest birthday estimate ($2^{128}$ classical and roughly $2^{256/3}$ quantum for an ideal 256-bit digest, subject to the model): the group has $2560$ bits of entropy at $256$-bit $p$, against $4096$ bits of raw output, so the raw output carries $1536$ redundant bits.

\subsection{Inheritance from and to $\SL_4$}
Every element of $\Sp_4(\F_p)$ lies in $\SL_4(\F_p)$; an attack valid for arbitrary generator pairs and for their generated subgroup can therefore apply. An attack assuming full $\SL_4$ generation or inverse letters need not transfer. Conversely, the soundness arguments for \cite{LeCoz25} and for this construction are the same argument: freeness plus entry growth for girth, strong approximation for surjectivity, expansion for mixing, and thinness against lifting. An efficient short-positive-word collision algorithm valid for both platforms would break both raw constructions. The generators of \cite{LeCoz25} are powers of a superdiagonal and a subdiagonal unipotent; an attack that used that particular shape need not transfer to $T,U$, and we know of none.

\subsection{Symplectic structure}
We looked for a symplectic-specific weakness and found none. Four observations.

The invariant form carries no information about the hash value, since $\omega(Hx,Hy)=\omega(x,y)$ for every $H\in\Sp_4(\F_p)$ and every $x,y$.

A pairing-type leak of the kind exploited by MOV and Frey--R\"uck on elliptic curves needs a homomorphism from the platform group to an abelian group. $\Sp_4(\F_p)$ is perfect for $p\ge3$, so there is none. The matrix analogue of MOV, the eigenvalue reduction of the matrix discrete logarithm to field discrete logarithms, is irrelevant for a different reason: the problem here is factorisation in a non-abelian group, not a discrete logarithm.

The exceptional isomorphism $\mathrm{PSp}_4(\F_p)\cong\Omega_5(\F_p)$ (odd $p$) through the action on $\Lambda^2\F_p^4$ moves the hash to $5\times5$ orthogonal matrices. Orthogonal groups carry a spinor norm, which for a Cayley hash on $\SO_n$ would be a free first level of a subgroup tower. Here it is trivial on the image because $\Sp_4=\mathrm{Spin}_5$ maps onto $\Omega_5$, the kernel of the spinor norm. The spinor norm therefore provides no nontrivial quotient of this image; both $\SO$ and $\SU$ already have determinant one.

The generalised quadrangle $W(p)$ gives the maximal parabolics already counted in Table~\ref{tab:generic}; no subgroup of smaller index exists.

\subsection{Encoding collisions in Spinel}\label{sec:spinelencoding}
Olejnik and Naskrecki \cite[\S4.2]{Grinding26} observed the collision; we reproduce it as a specification check, not a new attack. In both arXiv versions of Spinel \cite[\S3]{Spinel26}, each nonzero byte is expanded in base three, its leading zeros are removed, and each surviving trit is incremented by one. The concatenation, without a byte boundary marker, is passed to a deterministic non-backtracking walk.

\begin{lemma}[Spinel encoding collisions, \cite{Grinding26}]\label{lem:spinelencoding}
Let $E$ denote the input-to-walk-symbol encoding in Spinel v1/v2. Then
\[
E(\texttt{04})=E(\texttt{01 01})=(2,2),\qquad
E(\texttt{01 04})=E(\texttt{04 01})=(2,2,2).
\]
The corresponding raw hashes and serialized digests coincide in each case. The second equality is length-preserving and remains valid if any fixed common byte prefix or suffix is added.
\end{lemma}
\begin{proof}
The minimal ternary representations of bytes \texttt{01} and \texttt{04} are respectively $1$ and $11$, mapping to $2$ and $22$. Their concatenations give the displayed equalities. Equal symbol strings select equal initial generators, and equality of the previous generator and next symbol implies equality of the next generator by the specified context map. Induction gives identical matrix products and serializations for either pair. This requires neither generator values nor a solution of the group navigation problem.
\end{proof}
If the zero byte is stripped to the empty string, as in the literal all-leading-zeros interpretation, inserting it anywhere also leaves the walk unchanged. The nonzero, equal-length witness avoids any ambiguity about this convention and defeats a length-only repair. The defect is non-unique decodability of the encoding, not merely absence of prefix-freeness. Distinct fixed-width codewords (as in Definition~\ref{def:hash}), or another uniquely decodable code, suffice to prevent this failure. We did not obtain the authors' C implementation, and do not infer an end-to-end signature forgery from this hash-specification result.

\subsection{A remark on Spinel's prime}\label{sec:spinel}
Spinel fixes $n=4$ and $p=2^{31}-1$ \cite[\S3]{Spinel26}. The subgroup-tower row of Table~\ref{tab:generic} applies to the Le Coz $\SL_4$ hash unchanged, since the minimal index of a proper subgroup is $p^3+p^2+p+1$ in $\SL_4(\F_p)$ as in $\Sp_4(\F_p)$. At $p=2^{31}-1$ that index is $2^{93.0}$, and Spinel's walk uses all four symbols $A^{\pm1},B^{\pm1}$, so the inverses that make the birthday search on the coset space available are present: the first level of the tower costs about $p^{3/2}=2^{46.5}$ by the accounting of Table~\ref{tab:generic}, against $2^{384}$ at a $256$-bit prime, and the floor $p\ge2^{86}$ that the same accounting sets for $128$-bit security is missed by $55$ bits. The group entropy $\log_2|\SL_4(\F_p)|=465$ bits and the $512$-bit raw digest are not the issue; the tower is. This is the generic accounting, not an attack: the lower levels of the tower have their own cost, which Table~\ref{tab:generic} takes to be no larger, in the attacker's favour. Spinel's specified hash has the encoding collisions of Lemma~\ref{lem:spinelencoding} \cite[\S4.2]{Grinding26} independently of this cost estimate. The positive-word illustration in Table~\ref{tab:window} is not an exact-lift estimate for Spinel's full non-backtracking walk; the actual generator parameters and all four signed matrices would be needed.

\subsection{What a break would look like}
The honest summary is that collision resistance of $\Hraw$ rests on the absence of an algorithm, exactly as for \cite{LeCoz25}, and that a platform-independent collision algorithm could threaten both, but the two are not proved equivalent. The ambient group, generator pair, allowed word alphabet and target length can all matter.

\section{Cost and output size}\label{sec:cost}

One step of the walk multiplies the current $4\times4$ state on the right by $T$ or $U$. Because the entries of $T$ and $U$ are small integers, neither step needs a general modular multiplication:
\begin{align*}
(HT)_{i\ast}&=(h_0,\ h_1,\ h_2,\ h_3+h_1),\\
(HU)_{i\ast}&=(h_0+4h_2,\ h_0+h_1+4h_2-5h_3,\ h_2-h_3,\ h_3),
\end{align*}
for each row $(h_0,h_1,h_2,h_3)$. A $T$-step is four $256$-bit additions with reduction and a $U$-step is about a dozen additions, two small-scalar multiplications and five reductions per row. With four-limb arithmetic in C this is of the order of $40$ cycles for a $T$-step and $200$--$250$ for a $U$-step, about $1\,200$ cycles per input byte, against $10$--$15$ cycles per byte for software SHA-256, a ratio of order $10^2$. A byte-at-a-time variant that precomputes the $256$ products for each byte value and performs one full $4\times4$ product per byte costs $64$ Montgomery multiplications, about $3\,500$ cycles per byte, and is slower. The pure-Python reference ran at about $58$\,KiB/s in bit-step mode in the verification environment; throughput is machine-dependent.

The raw output is $4096$ bits with $2560$ bits of entropy, and the digest is $256$ bits. We see no reason to project to a row or a canonical form: the serialisation is injective, so the input to SHAKE256 retains the entire raw state, and truncation before hashing only gives an attacker a smaller target.

\section{Comparison with the $\SL_n(\F_p)$ hash}\label{sec:comparison}

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{3.3cm}p{5.1cm}p{5.1cm}}
\toprule
 & Le Coz et al. \cite{LeCoz25}, instance $n=4$ & this note\\
\midrule
Generators & powers $\tilde A^{\ell},\tilde B^{\ell}$ of $\tilde A=I+aE_{\rm super}$, $\tilde B=I+bE_{\rm sub}$, $a,b\ge2$, with congruence conditions on $(n,a,b)$ & $T$, $U$ of \eqref{eq:TU}, entries in $[-5,5]$\\
Freeness & via Arzhantseva--Biswas, Theorem~2.1 & ping-pong, \cite[Theorem~1]{BT14}, re-verified in Section~\ref{sec:decoder}\\
Thinness & ``usually'' thin, not proved for the instance & proved, \cite[Theorem~1]{BT14}\\
Zariski density & of the pair, via the same theorem & \cite[Theorem~6.5]{BH89}\\
Surjectivity mod $p$ & all $p\ge p_0$, $p_0$ not explicit & every odd $p$, \cite{DFH20} via our Theorem~\ref{thm:surj} certificate\\
Worst-case growth rate $\log_2\jsr$ & not computed; $\log_2(nc)$ used & $1.1629$, Theorem~\ref{thm:jsr}\\
Undirected girth / positive-word window (different metrics) & $\lfloor\log(p-1)/\log(nc)\rfloor$ & $217$ bits by the joint spectral radius; at most $218$ for uniform exact lifts\\
Raw output invertible & positive-word restriction only, as analysed in Section~\ref{sec:window} & all messages $\le217$ bits, by ping-pong decoding\\
Formal verification & none & Lemma~\ref{lem:irred}, Theorems~\ref{thm:decoder} and~\ref{thm:window}, Corollary~\ref{cor:digest} in Lean~4 + Mathlib \cite{Lean26}\\
Expansion & \cite{SGV12} & \cite{SGV12}\\
Group entropy & $\log_2|\SL_4(\F_p)|\approx15\log_2p$ & $\log_2|\Sp_4(\F_p)|\approx10\log_2p$\\
Minimal subgroup index & $p^3+p^2+p+1$ & $p^3+p^2+p+1$\\
Collision resistance & conjectural & conjectural\\
\bottomrule
\end{tabular}
\caption{Side by side.}\label{tab:compare}
\end{table}

The $\Sp_4$ instance has a certified generator pair and smaller generator entries, hence cheaper steps and a stronger certified positive-word length in the instances examined. The positive-word bound is not directly comparable to undirected girth. It has two thirds of the entropy per matrix and the same minimal subgroup index. Neither has an established cryptographic security proof; the comparison does not establish equivalence or a security advantage.

\section{Requirements on a thin-generator Cayley hash}\label{sec:requirements}

The following are design checks for the particular full-group, thin-generator approach. Some are sufficient criteria rather than logical necessities, and some require nontrivial proofs or certificates.

\begin{enumerate}
\item \emph{Infinite order and no short relations.} Both generators, and every short word in them, must have infinite order in $G(\Z)$. The Brav--Thomas row $(\tfrac15,\tfrac25,\tfrac35,\tfrac45)$, with $U$ as in \eqref{eq:TU} and $(d,k)=(5,5)$, generates a thin Zariski-dense subgroup of $\Sp_4(\Z)$, and $(TU)^5=I$, so the $10$-bit word $0101010101$ collides with the empty binary word for every $p$ (repeat it four times for a byte-aligned collision). Zariski density and thinness of the group do not exclude this; freeness of the pair does.
\item \emph{Density of the pair.} Zariski density must hold for the subgroup generated by the two chosen elements, not merely for an ambient thin group from which they are taken. Two symplectic transvections generate a subgroup of an $\SL_2$ or commute.
\item \emph{Surjectivity at the prime in use.} Strong approximation gives surjectivity for almost all $p$; the specification must certify it at its $p$. The quintic pair above reduces modulo $5$ to a group of order $625$. The spanning, connectivity and classification hypotheses of the transvection certificate in Section~\ref{sec:surj} provide one sufficient test.
\item \emph{Injective message encoding.} The map on complete messages to walk-symbol strings must be injective to exclude encoding-only collisions. Per-symbol injectivity alone does not suffice. Fixed-width distinct codewords or a uniquely decodable variable-length code suffice; prefix-freeness is sufficient but not necessary. Lemma~\ref{lem:spinelencoding} illustrates the failure \cite[\S4.2]{Grinding26}.
\item \emph{Length below which the raw output is invertible.} The specification should state the message length below which the integer lift is exact and the raw output is recoverable by peeling (here about $270$ bits), and avoid raw-mode use on such inputs where preimage secrecy is required.
\item \emph{Entropy from the group order.} Output entropy is at most $\log_2|G|$, with equality for the uniform distribution; serialization length is not entropy.
\end{enumerate}
Item~5 is now two numbers rather than one: the worst-case rate $\log_2\jsr$, which fixes the length below which every message is recoverable and which a certificate of the kind in Section~\ref{sec:girth} can pin, and the typical rate $\chi$, which fixes the length below which most messages are; for this construction they are $1.163$ and $0.919$ bits per step, giving $217$ and about $277$ bits.

\section{Open problems}

\begin{enumerate}
\item Is there an algorithm for factorisation or balance in $\Cay(\Sp_4(\F_p),\{T,U\})$ with cost below the illustrative inverse-enabled first-level tower cost $p^{3/2}$? The same question for the $\SL_4$ pair of \cite{LeCoz25} has been open since 2022.
\item The maximal uniform symmetric-residue exact-lift length is pinned to $217$ or $218$ bits. This need not bound other collision-length methods. Any proof that messages of, say, $300$ bits cannot collide needs an argument that sees the residue classes of the entries rather than their size. Is there one, even for a single additional bit?
\item What is the spectral gap of $\Cay(\Sp_4(\F_p),\{T^{\pm1},U^{\pm1}\})$ itself, as opposed to its $\PP^3$ quotient, for small $p$? The group has $9.4\times10^6$ elements at $p=5$ and $2.8\times10^8$ at $p=7$, within reach of sparse methods.
\item Is there an attack on the $\SL_4$ instance of \cite{LeCoz25} that uses the superdiagonal shape of its generators and fails for $T,U$? If not, the $\Sp_4$ instance hedges nothing.
\item At $10^2$--$10^3$ times the cost of SHA-256, the construction is justified only by the homomorphic property. Is there a protocol, incremental or parallel hashing or homomorphic authentication, in which that property together with a $2560$-bit state is worth the cost?
\item The greedy norm-peeling rule recovered every word of length at most $14$ and every random message with an exact lift. Is it correct on the whole exact-lift range, and if so for which norm? A proof would give a decoder that needs no ping-pong table.
\end{enumerate}

\section{Reproducibility and methodology}

The account below is a draft disclosure for the author to confirm before submission.

The target of the construction, a Cayley hash on $\Sp_4(\F_p)$ with thin-subgroup generators, was proposed by the human contributor as a test case for a classification of group-based hash constructions into primitives, compositions and parameters, developed with Claude Opus 4.7 (Anthropic). The literature search, the identification of the Brav--Thomas pair, the surjectivity certificate and its proof, the block-norm girth computation, the peeling and mixing experiments, the reference implementation, and the text of version~1 of this note were produced by Claude (Fable 5.2 and 5.1, Anthropic) in a single session on 3 January 2027 at the human contributor's direction. In a review pass of its own output the same system located the prior computation of Detinko, Flannery and Hulpke and flagged the surjectivity theorem as not new. The revision to version~2, in a second session on 3 January 2027 directed by a written work order prepared by the human contributor with Claude Opus 4.7, was also produced by Claude (Fable 5.2 and 5.1): the joint spectral radius computation and its rational certificate, the reconstruction and exact verification of the Brav--Thomas ping-pong table for this row, the decoder and its proof, the exact-lift window theorem and its application to the Le Coz and CHAMP pairs, the Spinel remark, the scripts \texttt{compute\_jsr.py} and \texttt{pingpong.py}, and the revised text. The work order had asked for a girth bound from a ping-pong contraction rate; the system reported that the requested inequality runs the wrong way for that purpose and substituted the joint spectral radius, and the human contributor accepted the substitution. Version~2 was then given to ChatGPT (OpenAI, GPT-6.2) with a work order for a Lean~4 formalisation of its structural statements; that system produced the Lean development supplied as ancillary material, audited it, and in doing so identified the four mathematical corrections and two qualifications listed under ``Formal verification'' above. Version~3, in a third session on 3 January 2027 directed by a work order prepared by the human contributor with Claude Opus 4.7, was produced by Claude (Fable 5.1): it checked the six points against the Lean sources and the manuscript, incorporated them, added Remark~\ref{rem:asymptotic} with the Barabanov reference and the length-free and bit-cost remarks of Section~\ref{sec:decoder}, and adjusted the assertion in \texttt{pingpong.py} that had encoded the overstatement of Section~\ref{sec:decoder}. The Lean development was not rebuilt in that session; its sources and logs were read and checked against the manuscript's data. Version~4 was revised with ChatGPT (OpenAI) following independent source searches, a replication of the Spinel encoding example and numerical tests of Sp4CH, and a review of the manuscript's attribution, exact-lift claims and security wording. The original Lean sources and v3 logs are retained; the accompanying verification report records the status of the fresh formal build. All mathematical content in this submission was reported as read and verified by the author, who is responsible for the content.

\appendix

\section{Reference implementation}

The following Python module implements Definition~\ref{def:hash}. The complete files, including the certificate and experiment scripts whose outputs are reported above, are supplied as supplementary material.

\begin{lstlisting}[language=Python]
P = 2**256 - 189
D, K = 4, 5
T = ((1,0,0,0),(0,1,0,1),(0,0,1,0),(0,0,0,1))
U = ((1,1,0,0),(0,1,0,0),(D,D,1,0),(0,-K,-1,1))
I4 = ((1,0,0,0),(0,1,0,0),(0,0,1,0),(0,0,0,1))

def step_T(H):            # H -> H T
    return tuple((r[0], r[1], r[2], (r[3] + r[1]) % P) for r in H)

def step_U(H):            # H -> H U
    out = []
    for h0, h1, h2, h3 in H:
        d = D * h2
        out.append(((h0 + d) % P, (h0 + h1 + d - K*h3) % P, (h2 - h3) % P, h3))
    return tuple(out)

def hash_raw(data: bytes):
    H = I4
    for byte in data:
        for i in range(7, -1, -1):
            H = (step_T, step_U)[(byte >> i) & 1](H)
    return H

def hash_digest(data: bytes, outlen=32):
    import hashlib, struct
    raw = b"".join(x.to_bytes(32, "big") for row in hash_raw(data) for x in row)
    s = hashlib.shake_256()
    s.update(b"Sp4CH-v0"); s.update(struct.pack(">Q", 8*len(data))); s.update(raw)
    return s.digest(outlen)
\end{lstlisting}

\section{Certificate data}

For the record, the integer data behind Theorems~\ref{thm:surj}, \ref{thm:jsr}, \ref{thm:girth} and~\ref{thm:decoder}.

Directions $v_i=U^ie_2$ and their Gram matrix $\bigl(\omega(v_i,v_j)\bigr)$ over $\Z$:
\[
\begin{pmatrix}0&-5&-14&-31\\5&0&-5&-14\\14&5&0&-5\\31&14&5&0\end{pmatrix},\qquad \det[v_0\,v_1\,v_2\,v_3]=16=2^4 .
\]
Group orders of $\langle T,U\rangle\bmod p$ by Schreier--Sims on $\F_p^4\setminus\{0\}$: $12$ at $p=2$; $51\,840$ at $p=3$; $9\,360\,000$ at $p=5$; $276\,595\,200$ at $p=7$; the last three equal $|\Sp_4(\F_p)|=p^4(p^2-1)(p^4-1)$.

Exact $N(L)$ for $L=1,\dots,18$: $9$, $21$, $47$, $89$, $205$, $507$, $1\,220$, $2\,677$, $5\,289$, $12\,642$, $30\,509$, $68\,329$, $150\,673$, $315\,531$, $761\,573$, $1\,726\,593$, $3\,844\,792$, $8\,479\,415$.

Extremal word $W=UUUTTUUUTTUUUT$, $\operatorname{tr}M_W=-79625$, characteristic polynomial $x^4+79625x^3+30288x^2+79625x+1$; the shorter candidates $UUUT$ and $UUUTT$ have characteristic polynomials $(x+1)^2(x^2+25x+1)$ and $x^4+58x^3+98x^2+58x+1$. The $105$ rational vertices of the invariant polytope and the $210$ representation certificates are in \texttt{compute\_jsr.json}; the norm constants are
\begin{gather*}
\|e_i\|_{P^*}=(0.438653,\,1.101867,\,2.262215,\,2.565135),\\ \|e_j\|_P\le(7.599947,\,1.172180,\,4.309229,\,2.716623),
\end{gather*}
with $d_5\le62.496554$ attained at the suffix $UTTUU$ on $e_2$. Witness for the ceiling: the prefix of length $219$ of $(UTTUUUTTUUUTUU)^\infty$.

Decoder: $s=(12,-84,71,-90)^{\mathsf T}$ and
\[
D=48M^{-1}=\begin{pmatrix}0&48&0&0\\48&0&0&0\\-24&26&12&0\\-26&0&0&-12\end{pmatrix}.
\]
Sign table of the ping-pong verification for $(d,k)=(4,5)$, $j=1,\dots,6$ ($m\equiv j\bmod 6$, all $m\ge1$): rows of $M^{-1}R^jM$ that are nonnegative, respectively nonpositive, are $\{2,4\},\{1,3\}$ for odd $j$ and $\{1,3\},\{2,4\}$ for even $j$; for $N^{-1}R^jM$ the roles are exchanged; $M^{-1}T^{-1}R^jM$ and $M^{-1}T^{-1}R^jN$ are entirely $\ge0$ for odd $j$ and $\le0$ for even $j$; $N^{-1}TR^jM$ and $N^{-1}TR^jN$ are entirely $\le0$ for odd $j$ and $\ge0$ for even $j$; in every case the matrix with $R^jZ$ in place of $R^j$ has the same pattern.


\begin{thebibliography}{99}

\bibitem{BHT98} G.~Brassard, P.~H\o yer and A.~Tapp, \emph{Quantum cryptanalysis of hash and claw-free functions}, LATIN 1998, LNCS 1380, 163--169; arXiv:quant-ph/9705002 (preprint title: Quantum Algorithm for the Collision Problem).

\bibitem{BMS67} H.~Bass, J.~Milnor and J.-P.~Serre, \emph{Solution of the congruence subgroup problem for $\SL_n$ $(n\ge3)$ and $\Sp_{2n}$ $(n\ge2)$}, Publ. Math. IH\'ES 33 (1967), 59--137.

\bibitem{BH89} F.~Beukers and G.~Heckman, \emph{Monodromy for the hypergeometric function ${}_nF_{n-1}$}, Invent. Math. 95 (1989), 325--354.

\bibitem{Barabanov88} N.~E.~Barabanov, \emph{Lyapunov indicators of discrete inclusions, I--III}, Autom. Remote Control 49 (1988), 152--157, 283--287, 558--565.

\bibitem{BDN22} J.~Bajpai, D.~Dona and M.~Nitsche, \emph{Thin monodromy in $\Sp(4)$ and $\Sp(6)$}, arXiv:2112.12111 (2022).

\bibitem{BT00} V.~D.~Blondel and J.~N.~Tsitsiklis, \emph{The boundedness of all products of a pair of matrices is undecidable}, Systems Control Lett. 41 (2000), 135--140.

\bibitem{BT14} C.~Brav and H.~Thomas, \emph{Thin monodromy in $\Sp(4)$}, Compos. Math. 150 (2014), 333--343.

\bibitem{CHAMP26} A.~Demin, A.~Ovchinnikov and V.~Shpilrain, \emph{CHAMP: Cayley hashing with matrix products}, arXiv:2610.04442, IACR ePrint 2026/2515 (2026).

\bibitem{DOS26b} A.~Demin, A.~Ovchinnikov and V.~Shpilrain, \emph{Bounds on the girth of the Cayley graph and minimum collision length for Cayley hash functions based on matrices}, \href{https://arxiv.org/abs/2612.35008}{arXiv:2612.35008v1} (21 December 2026).

\bibitem{Cooperstein78} B.~N.~Cooperstein, \emph{Minimal degree for a permutation representation of a classical group}, Israel J. Math. 30 (1978), 213--235.

\bibitem{DFH18} A.~S.~Detinko, D.~L.~Flannery and A.~Hulpke, \emph{Zariski density and computing in arithmetic groups}, Math. Comp. 87 (2018), 967--986.

\bibitem{DFH20} A.~S.~Detinko, D.~L.~Flannery and A.~Hulpke, \emph{Experimenting with symplectic hypergeometric monodromy groups}, Exp. Math. 32 (2023), no.~1, 88--96 (online 2020), \href{https://doi.org/10.1080/10586458.2020.1780516}{doi:10.1080/10586458.2020.1780516}; arXiv:1905.02190.

\bibitem{GIMS11} M.~Grassl, I.~Ili\'c, S.~Magliveras and R.~Steinwandt, \emph{Cryptanalysis of the Tillich--Z\'emor hash function}, J. Cryptology 24 (2011), 148--156.

\bibitem{GP13} N.~Guglielmi and V.~Yu.~Protasov, \emph{Exact computation of joint spectral characteristics of linear operators}, Found. Comput. Math. 13 (2013), 37--97.

\bibitem{Grinding26} L.~Olejnik and B.~Naskrecki, \emph{AI Grinding for Fun and Cryptanalysis}, \href{https://arxiv.org/abs/2608.21986}{arXiv:2608.21986} (22 August 2026), \S4.2.

\bibitem{HMST11} K.~G.~Hare, I.~D.~Morris, N.~Sidorov and J.~Theys, \emph{An explicit counterexample to the Lagarias--Wang finiteness conjecture}, Adv. Math. 226 (2011), 4667--4701.

\bibitem{Jungers09} R.~Jungers, \emph{The joint spectral radius: theory and applications}, Lecture Notes in Control and Information Sciences 385, Springer, 2009.

\bibitem{KAT27} K.~Kuramitsu, Y.~Aikawa and T.~Takagi, \emph{Generalized Z\'emor Hash Functions: A Coset-Based Lifting Attack and Collision-Free Bounds from Matrix-Norm Growth}, Cryptography and Coding (IMACC 2026), LNCS 17350 (2027), 199--220.

\bibitem{Kantor79} W.~M.~Kantor, \emph{Permutation representations of the finite classical groups of small degree or rank}, J. Algebra 60 (1979), 158--168.

\bibitem{LW95} J.~C.~Lagarias and Y.~Wang, \emph{The finiteness conjecture for the generalized spectral radius of a set of matrices}, Linear Algebra Appl. 214 (1995), 17--42.

\bibitem{Lean4} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, CADE 28, LNCS 12699 (2021), 625--635.

\bibitem{Lean26} \emph{Sp4CH: structural Lean formalisation}, Lean 4.19.0 with Mathlib v4.19.0, produced with ChatGPT (OpenAI, GPT-6.2) from version~2 of this note, 3 January 2027; supplied in the ancillary directory \texttt{anc/} (namespace \texttt{Sp4CH/}) with build, audit and test logs.

\bibitem{LeCoz25} C.~Le~Coz, C.~Battarbee, R.~Flores, T.~Koberda and D.~Kahrobaei, \emph{Post-quantum hash functions using $\SL_n(\F_p)$}, Adv. Math. Commun. 19 (2025), no.~3, 996--1009; \href{https://doi.org/10.3934/amc.2024037}{doi:10.3934/amc.2024037}; arXiv:2207.03987v3.

\bibitem{Mathlib} The mathlib Community, \emph{The Lean mathematical library}, CPP 2020, 367--381.

\bibitem{MKS} W.~Magnus, A.~Karrass and D.~Solitar, \emph{Combinatorial group theory}, 2nd ed., Dover, 1976.

\bibitem{Mejstrik20} T.~Mejstrik, \emph{Algorithm 1011: Improved invariant polytope algorithm and applications}, ACM Trans. Math. Software 46 (2020), no.~3, Art.~29.

\bibitem{MT16} C.~Mullan and B.~Tsaban, \emph{$\SL_2$ homomorphic hash functions: worst case to average case reduction and short collision search}, Des. Codes Cryptogr. 81 (2016), 83--107.

\bibitem{PLQ08} C.~Petit, K.~Lauter and J.-J.~Quisquater, \emph{Full cryptanalysis of LPS and Morgenstern hash functions}, SCN 2008, LNCS 5229, 263--277.

\bibitem{PQ10} C.~Petit and J.-J.~Quisquater, \emph{Preimages for the Tillich--Z\'emor hash function}, SAC 2010, LNCS 6544, 282--301.

\bibitem{PQ13} C.~Petit and J.-J.~Quisquater, \emph{Rubik's for cryptographers}, Notices Amer. Math. Soc. 60 (2013), 733--739.

\bibitem{RS60} G.-C.~Rota and G.~Strang, \emph{A note on the joint spectral radius}, Indag. Math. 22 (1960), 379--381.

\bibitem{SGV12} A.~Salehi Golsefidy and P.~P.~Varj\'u, \emph{Expansion in perfect groups}, Geom. Funct. Anal. 22 (2012), 1832--1891.

\bibitem{Slaughter26} F.~Slaughter, \emph{CHAMPing at the Bit: Short Square-Root Collisions for Two-Generator Cayley Hashes}, \href{https://eprint.iacr.org/2026/2713}{IACR ePrint 2026/2713} (1 November 2026).

\bibitem{Spinel26} A.~Cherkaoui, F.~Heravi, D.~Kahrobaei and S.~F.~Shahandashti, \emph{Spinel: a post-quantum signature scheme based on $\SL_n(\F_p)$ hashing}, IACR ePrint 2026/221; \href{https://arxiv.org/abs/2602.09882v2}{arXiv:2602.09882v2} (11 February 2026).

\bibitem{TB97} J.~N.~Tsitsiklis and V.~D.~Blondel, \emph{The Lyapunov exponent and joint spectral radius of pairs of matrices are hard---when not impossible---to compute and to approximate}, Math. Control Signals Systems 10 (1997), 31--40.

\bibitem{TZ94} J.-P.~Tillich and G.~Z\'emor, \emph{Hashing with $\SL_2$}, CRYPTO 1994, LNCS 839, 40--49.

\bibitem{TZ08} J.-P.~Tillich and G.~Z\'emor, \emph{Collisions for the LPS expander graph hash function}, EUROCRYPT 2008, LNCS 4965, 254--269.

\bibitem{ZS76} A.~E.~Zalesskii and V.~N.~Serezhkin, \emph{Linear groups generated by transvections}, Math. USSR-Izv. 10 (1976), no.~1, 25--46.

\bibitem{Zemor91} G.~Z\'emor, \emph{Hash functions and graphs with large girths}, EUROCRYPT 1991, LNCS 547, 508--511.

\end{thebibliography}
\end{document}